%% file: main.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{linktoc=all,pdfauthor={Skander Jeddi},pdftitle={Coherent Relative Recovery of Subspace Arrangements}}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{booktabs}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\U}{\mathrm U}

\newcommand{\dd}{\mathrm d}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ket}[1]{\left|#1\right\rangle}
\newcommand{\bra}[1]{\left\langle#1\right|}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\per}{per}
\title[Coherent relative recovery of subspaces]{Coherent Relative Recovery of Subspace Arrangements:\\
Replication Thresholds, Port-Cycle Separation, and Statistical Precision}
\author{Skander Jeddi}
\date{2 January 2027 (version 2)}
\subjclass[2020]{15A42, 15A69, 20C30, 81Q20, 81P45}
\keywords{Subspace arrangements, Slater states, coherent replication, Gram matrices, gain graphs, Clifford algebras, quantum statistical inverse problems}
\begin{document}
\begin{abstract}
We study relative subspace geometry from the full common-unitary twirl of labeled exterior wedges, equivalently from the full word-register observation in the Dual Twirl model. This revised research companion to \emph{Exact Occupation Identification and Entanglement Spectra of Hierarchical Slater States} retains the original separation, Clifford, port-cycle, tagging and line-precision results. We give exact ordered-trace extraction, stable finite scalar-probe compression and adaptive constituent-sensitive recovery. A packed obstruction gives logarithmic rank-dependent fixed replication lower bounds; a subpolynomial upper follows from a cited external algebraic branching-program identity-detection theorem. For arbitrary ranks the full rank-copy coefficient data admit a uniform inverse H\"older modulus with exponent $1/(2\lfloor d/2\rfloor^2+(d\bmod2))$, and stronger intrinsic and local multiplicity bounds. For two fibers with $k$ free squared principal cosines, the sharp ideal quantum minimax copy complexity for combined Frobenius orbit loss is $\Theta(\varepsilon^{-4k}\log(1/\alpha))$ at any fixed positive coherent replica counts. Block winding gives a general multi-fiber lower bound; low-ambient recovery laws distinguish homogeneous and mixed-rank profiles, including a variance-sensitive mixed triple estimator. All access, external dependencies and unresolved cases are explicit. Neither general multi-fiber statistical sharpness nor optimal replication is asserted.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and access model}\label{sec:model}

This is the revised research companion, version 2 of \emph{Coherent Relative Recovery of Subspace Arrangements} \cite{companionv1}. It retains the earlier companion results and extends them in Sections~\ref{sec:constructive}--\ref{sec:small}. It is not a replacement of the published 55-page Slater V2 \cite{v2}. The exact source and public versions of both earlier papers remain unchanged. In particular, two different kinds of repetition must not be conflated: independent copies of an already twirled state for a statistical estimation task, and a new preparation with additional separately labeled wedge factors \emph{before one common twirl}. The latter changes the experiment and is not obtained by cloning an unknown state. Results concerning exact invariants or ideal collective measurements do not establish polynomial physical preparation, efficient laboratory tomography, or optimal gate complexity.

Let $E_i\subseteq\C^d$ be a labeled subspace of rank $n_i>0$ with frame isometry $U_i:\C^{n_i}\to\C^d$. Write
\[
 P_i=U_iU_i^*,\qquad G_{ij}=U_i^*U_j,\qquad
 s=\sum_i n_i,\qquad
 D_G(Z)=\det[ z_{ij}G_{ij} ]_{i,j=1}^m.
\]
We use the normalized alternating tensor $\omega(E_i)$, whose rank-one projector is independent of choice of frame, and the common-unitary Haar twirl
\[
 \mathcal T(P)=\int_{\U(d)}
 U^{\otimes s} \left(\bigotimes_i\ket{\omega(E_i)}\!\bra{\omega(E_i)}\right)
 (U^*)^{\otimes s}\,\dd U.
\]
In each fixed labeled profile, the preceding V2's Dual Twirl Theorem (Section~18, Theorem~18.1 of \cite{v2}) identifies this experiment with the full normalized physical word register by two fixed mutually reversing CPTP channels on the relevant family. It applies to every mixed state on the within-fiber alternating subspace, including arbitrary mixed singleton inputs. Appendix~\ref{app:inputs} gives the precise block identities and proofs of the three V2 inputs needed here, so all operating hypotheses can be checked without retrieving V2. The exact equality of the determinant and Haar data is independently explained below. The full word state is not merely its spectrum, the masses of its Schur sectors, or a binary antisymmetric-sector event.

\begin{lemma}[Determinant-coefficient data]\label{lem:equiv}
In a fixed profile, equality of $D_G$ is equivalent to equality of $\mathcal T(P)$.
\end{lemma}
\begin{proof}
Put $K=\prod_i S_{n_i}$, the within-fiber slots, and let $v$ be the tensor of the ordered frame vectors. The normalized wedge product is
$w=|K|^{-1/2}\sum_{\alpha\in K}\sgn(\alpha)T_\alpha v$,
where $T_\alpha$ permutes the slots. For $\pi\in S_s$ let $M_{ij}$ count the slots of fiber $i$ sent into fiber $j$. For a fixed consistent permutation convention, the coefficient $c_M=[Z^M]D_G$ equals
\[
 \sum_{\gamma\in K\pi K}\sgn(\gamma)
          \prod_a G_{a,\gamma(a)},
\]
where the displayed matrix entry is the flattened frame Gram. Permutations with this contingency matrix form precisely the double coset $K\pi K$. Each member has multiplicity $|K|^2/|K\pi K|$ in the double sum over left and right members of $K$. Expansion of the normalized wedge inner product gives
\[
 \sgn(\pi)\langle w,T_\pi w\rangle=\frac{|K|}{|K\pi K|}c_M.
\]
Reversing the convention for permutation action transposes all $M$ uniformly. Haar averaging is the Hilbert--Schmidt projection onto the common-unitary commutant. By classical Schur--Weyl duality that commutant is spanned by the slot permutations, even when some are linearly dependent. Their expectation values determine the twirl, proving both implications.
\end{proof}
The scalar entries of $Z$ are independent \emph{formal} variables, not physical non-Hermitian measurements. The equality model is invariant under block-unitary change of frames. Coherently replicating fiber $i$ $c_i$ times gives
\begin{equation}\label{eq:rep}
  D_G^{\mathbf c}(Z)=\det[Z_{ij}\otimes G_{ij}],
  \qquad Z_{ij}\in M_{c_i,c_j}(\C).
\end{equation}
This follows by grouping the newly labeled factors by original fiber. Marginalization of the common twirl yields any smaller replicate profile.

We will use the following classical trace separation fact (cf.\ Specht and the quiver version of Futorny--Horn--Sergeichuk \cite{fhs}).
\begin{lemma}[Trace separation]\label{lem:trace}
Two tuples $(P_i),(Q_i)$ of orthogonal projections on $\C^d$ are simultaneously unitarily congruent if and only if all ordered projection-word traces coincide.
\end{lemma}
\begin{proof}
Define the linear map sending each word in the first tuple to the same word in the second. Its well-definedness and injectivity follow by comparing the Hilbert--Schmidt squared norms of noncommutative polynomials via traces of $W^*W$. The resulting unital trace-preserving $*$-isomorphism of their finite-dimensional matrix $*$-algebras is implemented by an ambient unitary: in the decomposition into full matrix algebras, the trace records the multiplicity of each simple defining representation. The reverse implication is immediate.
\end{proof}

\section{Sharp statistical precision for fixed ranks}\label{sec:precision}

\subsection{Two fibers and sorted squared cosines}

\begin{theorem}[Sharp Johnson relative-spectrum precision]\label{thm:johnson}
Fix $a\ge b\ge1$, $d\ge a$, $s=a+b$, $h=\max(0,s-d)$ and $k=b-h$. Let $x_1,\ldots,x_b\in[0,1]$ be the sorted squared principal-angle cosines of a pair of ranks $a,b$ in $\C^d$. In the ideal complete two-fiber word-state or common-unitary Haar experiment, the minimax independent-copy count for sorted maximum squared-cosine error at most $\varepsilon$, with success probability at least $2/3$, for sufficiently small $\varepsilon>0$ depending only on $a,b,d$, is
\[
 \Theta_{a,b,d}(\varepsilon^{-2k})\quad(k>0).
\]
When $k=0$ no observations are needed. The lower bound permits arbitrary collective measurements. At confidence $1-\alpha$ the upper count gains $O(\log(1/\alpha))$ for fixed ranks.
\end{theorem}
\begin{proof}
Use the Johnson--Slater formula of V2, Section~7 (complete two-fiber spectra). For clarity, write $v=\binom{s}{b}$, $f_j=\binom{s}{j}-\binom{s}{j-1}$, and $w_r$ for the distribution of a sum of independent Bernoulli$(x_i)$ variables. The fixed Johnson-module projectors $\Pi_j$ have ranks $f_j$ and
\begin{equation}\label{eq:johnson}
 \rho(x)=\sum_{j=0}^b \frac{p_j(x)}{f_j}\Pi_j,\qquad
 p_j(x)=\frac{f_j}{v}\sum_{r\le j}w_r
  \frac{(j)_r(s-j+1)_r}{(a)_r(b)_r},
\end{equation}
where the symbol $(q)_r$ denotes a falling factorial. The ambient sector is $(2^j,1^{s-2j})$, conjugate to the ordinary word sector $(s-j,j)$. This formula follows at operator level from the signed distance Gram law proved again in Appendix~\ref{app:inputs}, not simply from eigenvalue multiplicities. In particular it holds also for $d<s$; sectors with $j<h$ then vanish.

Measuring the fixed $\Pi_j$ and preparing $\Pi_j/f_j$ recovers $\rho(x)$. Hence an arbitrary collective POVM on independent copies is reproducible from the independent classical labels $j$; no entangled measurement improves decision risk for this family. The triangular linear transform $w\mapsto p$ is invertible, with positive diagonal entries. The elementary symmetric coefficients $e_t(x)=\sum_{r\ge t}\binom rt w_r$ recover $\prod_i(z-x_i)$. At least $h$ roots equal one, so divide by $(z-1)^h$. On the resulting degree-$k$ monic polynomials the coefficient discrepancy is bounded by $C\norm{p-p'}_\infty$, since all operations are fixed linear maps on the feasible affine space.

We recall a uniform root estimate: if two monic degree-$k$ polynomials with roots in $[0,1]$ have coefficient discrepancy $\gamma$, their sorted roots differ by at most $C_k\gamma^{1/k}$. Indeed take the union of disks of radius $R$ about the first roots, with $R$ slightly larger than $(2C\gamma)^{1/k}$, such that boundaries have no circle tangencies. On each component boundary $|P|\ge R^k>C\gamma\ge|P-Q|$ for a fixed coefficient-sum bound $C$ on $|z|\le2$. Rouch\'e's theorem on the components, including oriented inner boundaries, gives matching root counts. The diameter of a component is at most $2kR$. Match inside components, and uncross the matching on the real axis. Larger values of $\gamma$ are absorbed into the constant. This works at coincident roots and endpoints.

Independent empirical sector frequencies and Hoeffding's inequality give simultaneous precision $C\sqrt{\log((b+1)/\alpha)/T}$. Project onto the compact feasible sector set in max norm (only existence is required); the fitted error is at most twice the empirical error. The root estimate proves the upper bound.

For the lower bound choose $Q(u)=\prod_{i=1}^k(u-i)$. For a fixed sufficiently small nonzero $c$, the roots $v_i$ of $Q(u)+c$ are distinct real roots in disjoint neighborhoods of the integers $i$, by opposite signs at the two ends of each neighborhood. At $t=1/2$ use roots $t+\delta i$ versus $t+\delta v_i$ and append $h$ unit roots. For small $\delta$ all nonunit roots are interior; the two degree-$k$ monic polynomials differ only by a constant $c\delta^k$. The configurations are feasible using $h$ shared lines, $k$ independent principal two-planes and $a-b$ extra first-fiber directions, since their total dimension is $s-h\le d$. Their sorted losses are $c_0\delta$ with $c_0>0$. By \eqref{eq:johnson} their sector distributions differ by $O(\delta^k)$. Below $h$ they vanish identically, while at $\delta=0$, $w_h=(1-t)^k>0$ ensures positivity for every sector $j\ge h$; those probabilities remain bounded away from zero. The elementary bound $D(p\|q)\le \sum_j(p_j-q_j)^2/q_j$ gives $O(\delta^{2k})$. Additivity under repetition and Pinsker's inequality give total variation at most $C\sqrt{T}\delta^k$. Taking $\delta=3\varepsilon/c_0$, the disjoint estimation balls would give a binary test with error at most $1/3$ under each alternative, so $T\ge c'\varepsilon^{-2k}$. Statistical sufficiency and the Dual Twirl transfer the bound to the stated experiments.
\end{proof}

\subsection{Invariant-degree law under high depolarization}

\begin{theorem}[First separating invariant degree]\label{thm:degree}
Fix $d\ge2$ and $s$ labeled singleton slots, possibly repeated labels, with competing fixed density matrices $A_i,B_i$ of trace one. Put $\tau=I_d/d$ and let $\rho_A(\eta)$ and $\rho_B(\eta)$ be their common twirls after local replacement by $\tau+\eta(A_i-\tau)$ or $\tau+\eta(B_i-\tau)$, respectively. If the polynomial difference has first nonzero coefficient at degree $k_0$, the minimax copy count for fixed pairwise constant-confidence discrimination as $\eta\downarrow0$ is
$\Theta_{A,B,d,s}(\eta^{-2k_0})$, even for collective measurements. If every coefficient vanishes, these experiments agree for all $\eta$. The index $k_0$ equals the least length of any distinguishing ordinary trace word using an available subset of distinct slots.
\end{theorem}
\begin{proof}
Each homogeneous coefficient is a sum over subsets $S$ of the twirls of tensor products of traceless $A_i-\tau$ on $S$, with $\tau$ on the complement. Distinct subsets occupy orthogonal tensor subspaces for Hilbert--Schmidt inner product, since a traceless factor sits against an identity in some slot; twirling preserves every partial trace zero. Thus first separation occurs on a least-cardinality subset. On that subset, permutations span the common-unitary commutant. Their contractions are products of traces of centered factors around ordered cycles. Expanding centered factors into ordinary words, and conversely expanding ordinary factors into centered plus scalar identities, gives equivalent moment conditions by induction on subset size. At a first difference one cycle of that length suffices; shorter cycle factors already agree. Repeated original labels are allowed only through distinct available slots.

Write $\Delta(\eta)=\eta^{k_0}\Delta_{k_0}+O(\eta^{k_0+1})$. The Hilbert--Schmidt norm has order $\eta^{k_0}$. Both states have eigenvalue floor $((1-\eta)/d)^s$, by positivity of each local factor and Haar averaging. Near $\eta=0$ this is a fixed positive lower bound. For states $\rho,\sigma$ of full support,
\[
 D(\rho\|\sigma)\le \log\Tr(\rho^2\sigma^{-1})
 \le\Tr((\rho-\sigma)^2\sigma^{-1})
 \le\norm{\sigma^{-1}}_{\rm op}\norm{\rho-\sigma}_F^2 .
\]
The first inequality follows by diagonalizing $\rho,\sigma$ and applying the concavity of log to the weights $p_i|\langle i,j\rangle|^2$; the second is $\log(1+u)\le u$ and normalization. Additivity and quantum Pinsker yield the lower bound. For the upper, use the fixed Hermitian contraction $\mathrm{sign}(\Delta_{k_0})$, whose expectation gap is $\eta^{k_0}\norm{\Delta_{k_0}}_1+O(\eta^{k_0+1})$, and average independent bounded observations. The same holds for the reversible singleton word experiment.
\end{proof}

For $m$ distinct labeled lines, pair overlaps determine the support and moduli of the correlation Gram $G$. On each support component choose a spanning tree and make its edges positive real via independent vector phases. An oriented simple cycle then determines the remaining fundamental chord phase. Thus all line orbits separate by word length at most $m$. This is the classical Gram-gauge/Bargmann argument \cite{chien,oszmaniec}. For $d\ge m\ge3$, take strict diagonal-dominant correlations supported on a chordless cycle $C_m$, with all edges of magnitude $t<1/2$ and holonomy $+1$ versus $-1$. Any closed walk of length less than $m$ has zero winding, including repeated labels and loops, so trace moments agree at smaller degrees. The length-$m$ cycle has opposite nonzero trace. Degree $m$ is therefore attained, and the worst fixed-pair high-noise exponent is $2m$. For $m=2$ separation is by squared overlap alone; $m=1$ has a unique orbit. The lower example requires $d\ge m$.

For arbitrary-rank normalized singleton projections $P_i/r_i$, collective trace-word separation is controlled by the length of the unital algebra generated by $P_i\oplus Q_i$ in $M_{2d}$. A spanning word set of length at most $L$ determines the functional $\Tr(\mathrm{top})-\Tr(\mathrm{bottom})$. The standard general bound of Shitov \cite{shitov} gives an available length $L=\lceil 4d\log_2(2d)+8d\rceil$; with $L$ distinct singleton slots of each label, Lemma~\ref{lem:trace} and Theorem~\ref{thm:degree} apply. This is not a solution of a matrix-algebra length conjecture or a minimal preparation budget.

\begin{theorem}[Uniform intrinsic line recovery]\label{thm:line}
For $m\ge3$ labeled lines, estimates of all squared pair overlaps and all oriented simple-cycle products to absolute error $\delta$ determine the common-unitary orbit to error at most $C_m\delta^{1/m}$ in the root-sum-square projector metric. For $m=2$ the exponent is $1/2$. These exponents are sharp for $d\ge m$.
\end{theorem}
\begin{proof}
It suffices to compare two feasible correlation Grams $G,H$ whose moments differ by at most $\delta$. Constants below depend only on $m$. Let $a=(4\delta)^{1/m}$, $c=1/(4m)$, and take $\delta$ small. The case $m=3$ also satisfies $\delta/a^2\le1/4$. Form the graph of $G$ edges of magnitude at least $a$ and choose a maximum spanning tree in each component. Gauge both Grams so these tree edges are positive. Each tree edge $r$ satisfies $\abs{h-r}\le\delta/r$, and $\abs{h/r-1}\le\delta/r^2$. For a chord whose tree path has magnitudes $r_1,\dots,r_l$, its magnitude is bounded by each $r_j$ by the spanning-tree choice. Comparing the simple-cycle product gives, with $R=\prod_jr_j$,
\[
 \abs{G_{ij}-H_{ij}}\le \delta/R+C_m\sum_j\delta/r_j.
\]
Indeed $\abs{\prod h_j/\prod r_j-1}\le C_m\sum_j\delta/r_j^2$ and $\abs{H_{ij}}\le r_j+\delta/r_j$.

Call a component large if it contains an edge of magnitude at least $c$. A path in its tree on $n$ vertices either contains such an edge or has length at most $n-2$: a path of length $n-1$ contains the whole tree, including a maximum edge. Thus $R\ge c a^{n-2}$. The chord comparison applies to every non-tree pair within the same component, including a pair omitted at the first threshold: its magnitude is less than $a$ and hence bounded by every path edge. For all such pairs in a large component $\delta/R=O(a^2)$ and $\sum_j\delta/r_j=O(a^2)$ (as $n\le m$ and $m\ge3$). Tree edges also differ by $O(a^2)$. In the other components the error is $O(a)$, since $R\ge a^{n-1}$. Edges between distinct first-threshold components have magnitude $O(a)$ in both Grams.

Now form the quotient multigraph on the large components with intercomponent edges of magnitude at least $a^2$. Choose a maximum spanning forest and gauge the remaining relative component phases to make its edges positive in both. For $m\ge4$, $\delta/a^4\le1/4$; for $m=3$ two large components are impossible. A chord between large components has a lifted simple tree path through $p$ components, with product at least
\[
 c^p(a^2)^{p-1}\prod_{i=1}^p a^{n_i-2}
 \ge c^m a^{m-2}.
\]
The earlier chord comparison still applies: all internal edges have magnitude at least $a$, and each quotient path edge is at least the chord magnitude. Hence every large--large Gram entry differs by $O(a^2)$, including omitted edges of magnitude below $a^2$. Good--large cross entries are $O(a)$; good--good off-diagonal entries are bounded by $c$ (within good components) or $a$ (otherwise), so the entire good principal Gram block has eigenvalues uniformly bounded below by $1/2$ in both Grams.

Realize the good columns by their positive square-root Grams in an aligned subspace. The Sylvester identity for positive square roots, $X(X-Y)+(X-Y)Y=X^2-Y^2$, gives a uniform Lipschitz bound here, so their synthesis matrices differ by $O(a)$. The projections of the large columns onto that subspace have coefficient matrices $G_{\rm good}^{-1/2}G_{\rm cross}$ and the analogous $H$ expression, both $O(a)$. Their residual Grams are Schur complements, differing by $O(a^2)$ because the cross Gram blocks are $O(a)$. The standard PSD square-root inequality in fixed size $\norm{\sqrt X-\sqrt Y}_F\le C_m\norm{X-Y}_F^{1/2}$ follows by spectral expansion (and scalar $(\sqrt x-\sqrt y)^2\le |x-y|$). Procrustes alignment of residual realizations, including rank-deficient cases, therefore gives $O(a)$ vector error within the available common ambient dimension. Indeed rectangular Gram realizations have optimal common-unitary vector distance no greater than the distance between their square-root Grams, by polar decomposition and the trace-norm formula for the optimum. Projector error is at most $\sqrt2$ times the vector error. If there are no good columns, directly apply the same residual argument. Compactness supplies a coarse constant for larger $\delta$.

For sharpness use the two strictly diagonally dominant cycle Grams above, with holonomies $+1,-1$ and edge magnitude $t$. All moments differ by at most $2t^m$, while any vertex gauge has maximum edge error at least $2t/m$: telescoping the products of unit edge phases gives a holonomy gap $2$. Any common unitary with small projector error yields phase-aligned vectors of no larger order of error and hence gauge-close Grams. Thus the orbit distance is at least a constant times $t$. For two lines the squared overlap $x$ determines the orbit; the Gram square-root bound yields an $O(\sqrt\delta)$ reconstruction (equivalently, align principal vectors), and $x=0$ versus $x=t^2$ proves sharpness.
\end{proof}

\begin{theorem}[Joint noise and accuracy]\label{thm:joint}
Fix $d\ge m\ge2$ and the known depolarization parameter $0<\eta\le1$. In the coherent singleton common-frame twirl of $\rho_i=\eta P_i+(1-\eta)I/d$, the worst-case number of independent observations required for orbit accuracy $\epsilon$ at fixed success probability exceeding $1/2$ is $\Theta_{d,m}((\eta\epsilon)^{-2m})$ for sufficiently small $\epsilon$. The upper bound holds also in smaller ambient dimension.
\end{theorem}
\begin{proof}
For a simple cycle of length $l$,
\[
 \Tr(P_{i_1}\cdots P_{i_l})=\eta^{-l}
 \sum_{S\subseteq[l]}[-(1-\eta)/d]^{l-|S|}
 \Tr\Big(\prod_{j\in S}\rho_{i_j}\Big).
\]
Each noisy trace word is an expectation of a bounded permutation contraction on the common-frame product state; estimate real and imaginary parts separately. Coefficient absolute sums are at most $2^m\eta^{-m}$, so accuracy $O(\eta^m\epsilon^m)$ in finitely many noisy measurements followed by compact feasible fitting and Theorem~\ref{thm:line} gives the claimed upper bound.

For the lower bound select the cycle pair with $t\asymp\epsilon$. The twirl expansion in $\eta$ has identical terms supported on fewer than $m$ labels, by trace-word equality on every proper subset and the tensor-power permutation commutant. The difference is precisely $\eta^m$ times the pure difference. In the reversible word model for singleton labels the density matrix is the regular compression of $G^{\otimes m}/m!$; the pure difference has Hilbert--Schmidt norm $O_m(t^m)$, since only the two oriented full cycles differ. Its positive spectral floor is at least $(1-2t)^m/m!$. For $\eta\ge1/2$ the noisy density retains at least $\eta^m$ times this floor. For $\eta\le1/2$ the fully mixed component contributes weight at least $2^{-m}$ and has strictly positive floor in the word representation: every Specht sector occurs since $d\ge m$, with eigenvalues $q_\mu/(d^m f^\mu)$, where $q_\mu=\dim \mathbb{S}_\mu\C^d$. Thus the relative entropy bound in Theorem~\ref{thm:degree} gives $O_{d,m}(\eta^{2m}t^{2m})$. Pinsker and disjoint orbit balls force the stated number of copies. For $m=2$, the swap sector probability is $(1+\eta^2x+(1-\eta^2)/d)/2$; comparing $x=0,t^2$ gives relative entropy $O(\eta^4 t^4)$ with both probabilities bounded away from $0,1$. This proves the claim without requiring physically efficient collective measurement implementation.
\end{proof}

\begin{theorem}[Effective inverse on an identifying profile]\label{thm:effective}
Fix $m$ labeled orthogonal projections of ranks $r_i$ on $\C^d$, and an identifying finite observation profile. For the common twirl of the exterior-wedge product put $D=\max(2,\sum_i r_i)$; for coherent replicated profiles replace the sum by the total number of slots. Alternatively take $D$ to be at least two and at least the maximum degree of a finite invariant polynomial observation vector separating the fixed rank class. Set
\[
 N=2md^2,\qquad E=D(6D-3)^{N-1}.
\]
There is a profile-dependent $C$ such that the intrinsic orbit distance obeys
\[
 \Delta(P,Q)\le C\|\mathcal T(P)-\mathcal T(Q)\|_1^{1/E}.
\]
The word-data trace norm is identical by the reversible channels. For invariant polynomial observations the same inequality holds with their Euclidean discrepancy instead of the trace norm. At fixed identifying full-word profile, $O_{\rm profile}(\epsilon^{-2E}\log(1/\alpha))$ independent ideal observations suffice existentially for orbit accuracy $\epsilon$ and failure probability at most $\alpha$.
\end{theorem}
\begin{proof}
Use orthonormal real coordinates on Hermitian matrices, with a pair of tuples in $\R^N$. Form the real polynomial vector $F(P,Q)$ of entries of $P_i^2-P_i,Q_i^2-Q_i$, the trace-rank equations, and real and imaginary entries of the difference of observations. The wedge-density of a rank-$r$ projection is the compression of $P^{\otimes r}$ to the alternating subspace, a polynomial extension to all Hermitian coordinates; tensor product and fixed Haar averaging preserve degree at most the total slot count. All constraint polynomials have degree at most two. The zero set $Z$ is exactly the compact set of equivalent pairs by the separating hypothesis. Choosing a closest equivalent pair $(P',Q')$ and aligning it by a unitary gives
\[
 \Delta(P,Q)\le \|P-P'\|_{F,\mathrm{tup}}+\|Q-Q'\|_{F,\mathrm{tup}}
 \le\sqrt2\,\operatorname{dist}((P,Q),Z).
\]
The effective polynomial-map inequality of Kurdyka--Spodzieja \cite[Corollary 10]{kurdyka} gives $\|F(x)\|\ge c[\operatorname{dist}(x,Z)/(1+\|x\|^2)]^E$. On the compact feasible pair set the denominator is bounded and the constraint coordinates vanish, so rearranging proves the modulus (Hilbert--Schmidt data norm is at most trace norm). For the statistical claim estimate the fixed finite Hermitian matrix-element contractions to $O(\epsilon^E)$ precision using independent bounded measurements and fit a nearest feasible datum. The union bound and Hoeffding yield the stated count for fixed observation dimensions, with no efficient optimization, implementation or preparation claim. On a non-identifying profile this method only bounds distance to equality of observations, not the orbit distance. The degree bound for a separating trace-word profile can be used instead when those observations are available. General spectra alone do not provide the required identifying hypothesis.
\end{proof}

\section{Independent internal labels and symmetric-sector optimization}\label{sec:labels}

Let $A,B$ be independent labeled systems of $n$ slots; each may be internally correlated, but their joint state is a product between the two systems. In a real orthogonal Specht model write $R^B_\mu$ for the reduced positive operator on $S^\mu$ after projecting to the $\mu$-isotypic component and tracing the multiplicity space. Put $p^B_\mu=\Tr R^B_\mu$ and $D_B=p^B_{(n)}$. Labeling acts by the diagonal permutation action on the combined systems.

\begin{theorem}[Independent-label Fourier optimum]\label{thm:fourier}
The maximum combined symmetric weight over arbitrary independent auxiliary states $A$ equals
\[
 \max_{\mu\ {\rm available\ in}\ A}\frac{\lambda_{\max}(R^B_\mu)}{f^\mu}.
\]
In particular, when the auxiliary system can realize the trivial sector, a sufficient and necessary condition for no improvement by any available auxiliary state is $\lambda_{\max}(R^B_\mu)\le f^\mu D_B$ for each available $\mu$.
\end{theorem}
\begin{proof}
The diagonal averaging projector has no invariant vectors between non-isomorphic real irreducibles. On $S^\mu\otimes S^\mu$ it is the rank-one projector onto $(f^\mu)^{-1/2}\sum_j e_j\otimes e_j$. Consequently
\[
 D_{AB}=\sum_\mu \frac{1}{f^\mu}\Tr((R^A_\mu)^T R^B_\mu).
\]
The sector traces of $A$ sum to one. Each contribution is at most its sector trace times the corresponding maximum eigenvalue divided by $f^\mu$. Equality is attained by choosing a conjugate top eigenvector in a maximizing available sector and any multiplicity vector. The trivial-sector choice realizes $D_B$.
\end{proof}

For a product of unit vectors with Gram $G$, $D_B=\per(G)/n!$ and $p^B_{(1^n)}=\det G/n!$. The sign weight $b$ is at most $D_B$ by the classical permanent--determinant inequality. This remains true for convex mixtures of product states. Let $f_*=2$ for $n=3,4$ and $f_*=n-1$ for $n\ge5$, the minimum nontrivial, non-sign irreducible degree \cite{rasala}. Then $D_B\ge(1-b)/(1+f_*)$ is sufficient, by the trace bound on each intermediate block. One can strengthen it using the classical determinant lower bound for the Schur-power matrix of a correlation Gram \cite{bapat}:
\[
 R^B_\mu\succeq f^\mu b\,I,\qquad
 \frac{\lambda_{\max}(R^B_\mu)}{f^\mu}\le b+\frac{p^B_\mu-(f^\mu)^2b}{f^\mu}.
\]
The first formula follows by Fourier decomposition of the regular Schur power, whose normalized eigenvalues are at least $b$; the factor $f^\mu$ accounts for the multiplicity-normalization of the Fourier block. These inequalities are linear in the original state before taking the maximum. All other sectors contribute at least their dimension-squared times $b$, so the sufficient threshold becomes
\[
 D_B\ge \frac{1-(n!-1-f_*)b}{1+f_*}.
\]
For $n=2$ the two one-dimensional sectors alone prove no boost. These are sufficient tests for independent auxiliaries, not an asserted universal product-tag threshold.

\begin{theorem}[Phase-charge no-boost test]\label{thm:charge}
For a product state with correlation Gram $G$, write $j_\sigma=\prod_iG_{i,\sigma(i)}$. For each permutation other than the identity and individual transpositions, choose a transposition factorization of length $\ell_\sigma$, with multiplicity $N_e(\sigma)$ of edge transposition $e$. Set $\beta_\sigma=\abs{j_\sigma}$ if $\Re j_\sigma<0$, and $\beta_\sigma=\abs{\Im j_\sigma}$ otherwise. The charges $c_e=\sum_\sigma\beta_\sigma\ell_\sigma N_e(\sigma)$ give a sufficient no-boost test $\abs{G_e}^2\ge c_e$ for all edges. In particular for $n\ge3$, $\max_{i\ne j}\abs{G_{ij}}\le1/[11(n-2)]$ suffices (including arbitrary independent auxiliaries).
\end{theorem}
\begin{proof}
Purify the auxiliary state with the group acting trivially on the purifying space and write $a_\sigma=\langle v,U_\sigma v\rangle$, $d_e=1-a_e\ge0$. For any factorization, telescoping yields $\norm{(1-U_\sigma)v}^2\le 2\ell_\sigma\sum_e N_e(\sigma)d_e$. The imaginary part also obeys the required phase bound: writing $U_\sigma=U_{e_1}\cdots U_{e_\ell}$ and expanding the telescoping sum, each $\langle v,(U_e-I)v\rangle$ is real, while the error from preceding factors is bounded by $\sum_{i<j}2\sqrt{d_{e_i}d_{e_j}}\le(\ell-1)\sum_i d_{e_i}$. Thus $\abs{\Im a_\sigma}\le\ell\sum_eN_ed_e$ and $1-\Re a_\sigma\le\ell\sum_eN_ed_e$. More generally $\abs{1-a_\sigma}\le\ell\sum_i d_{e_i}$ follows by bounding the initial real terms by $\sum_i d_{e_i}$ and the complex telescoping errors by $(\ell-1)\sum_i d_{e_i}$. Averaging conjugate permutation contributions gives
\[
 n!(D_B-D_{AB})=\sum_\sigma\Re[j_\sigma(1-a_\sigma)]
 \ge \sum_e(\abs{G_e}^2-c_e)d_e.
\]
For the uniform test, factor each disjoint cycle by deleting a minimum-modulus edge and using its remaining adjacent path transpositions. If a permutation moves $k$ points, its total factorization length is at most $k-1$, each edge occurs at most once, and each used edge $e$ satisfies $|j_\sigma|\le |G_e|^2 r^{k-2}$: in its cycle the removed edge is at most $|G_e|$, while a two-cycle already has both directed factors of that modulus. This holds for disjoint cycles as well, since the remaining $k-2$ factors each have modulus at most $r$. There is no charge when $j_\sigma=0$. The number of permutations moving $k$ points and charging a given edge is at most $2\binom{n-2}{k-2}(k-1)!$ and
\[
 \frac{c_e}{|G_e|^2}
 \le 2\sum_{l\ge1}(l+1)^2[(n-2)r]^l
 \le 113/125<1.
\]
Strict charges force $d_e=0$ on the corresponding edges at equality, hence invariance under the symmetric group generated by these transpositions.
\end{proof}
Product-label conjectures cannot be replaced by a larger independent-label optimization: product tags restrict the auxiliary feasible set. Classical counterexamples to universal permanent monotonicity and the permanent-on-top conjecture \cite{drury,pot} also preclude claiming unrestricted no boost.

\subsection{Conjugate-partition Schur-character tails}
For context, independent particlewise tags can produce boosts \cite{shchesnovich,drury}; their optimization on the correlation-matrix elliptope is polynomial in the matrix entries, but nonconvex and not a polynomial-time algorithm. The ordinary internal Specht sector weights of a product with correlation Gram $G$ are $p_\mu(G)=f^\mu\operatorname{Imm}_\mu(G)/m!$. For line fibers these internal weights are ambient sector probabilities; the ordinary word sectors of V2 have conjugate labels $\mu^\top$ because of the sign twist. We retain this conjugation in using the V2 Sector-Character Order (Theorem 16.4 of \cite{v2}).

\begin{theorem}[Schur-tail and determinant-refined boost bounds]\label{thm:tail}
Let $G,A$ be $m$-by-$m$ correlation matrices, $1\le r<m$, and
\[
 w_r(\mu)=\frac{s_{\mu^\top}(1^r)}{s_{\mu^\top}(1^m)},\quad
 C_r(G)=\sum_\mu p_\mu(G)w_r(\mu),\quad
 T_r(G)=\sum_{\mu_1>r}p_\mu(G).
\]
Write $w_{\max}=w_r((1^m))$ and $w_{\min}=w_r((r^q,t))$, $m=qr+t$, $0\le t<r$ (omit the zero last part). Then
\[
 T_r(G\circ A)\le1-C_r(G)/w_{\max}
 \le1-(w_{\min}/w_{\max})(1-T_r(G)).
\]
For $2\le r<m$, put $w_2=w_r((2,1^{m-2}))$ and $b'=\det(G\circ A)/m!$. A further bound is
\[
 T_r(G\circ A)\le1-C_r(G)/w_2+
       (w_{\max}/w_2-1)b'
 \le1-C_r(G)/w_2+(w_{\max}/w_2-1)/m!.
\]
For $r=m-1$ these are bounds on the bosonic symmetric weight $D(G\circ A)$, with $w_{\min}/w_{\max}=(2m-1)/(m^2-1)$ and, for $m\ge3$, $w_2/w_{\max}=(m-2)(2m-1)/(2(m-1)^2)$. At $r=1$ the order instead gives determinant monotonicity.
\end{theorem}
\begin{proof}
Apply the sector-character comparison of V2 (Theorem 16.4, reproved in Appendix~\ref{app:inputs}) by continuity at $z=(1^r,0^{m-r})$, obtaining $C_r(G)\le C_r(G\circ A)$. Hook-content gives zero weight exactly when $\mu_1>r$, and otherwise
\[
 w_r(\mu)=\prod_{(i,j)\in\mu}\frac{r+i-j}{m+i-j}.
\]
Within the allowed shapes a dominance-increasing move of a box to a higher row strictly decreases $i-j$, hence the positive product decreases since $(r+c)/(m+c)$ is increasing. Such legal moves generate dominance, including intermediate shapes with first row at most $r$. The column is the unique dominance-minimum and $(r^q,t)$ the dominance-maximum by prefix sums; hence the stated extrema. For $r\ge2$ all other allowed shapes dominate $(2,1^{m-2})$, giving largest non-column weight $w_2$. Comparing the column's bottom box of content $m-1$ with its move to position $(1,2)$ of content $-1$ yields
\[
 w_2/w_{\max}=\frac{(r-1)(2m-1)}{(m-1)(r+m-1)}<1.
\]
Bounding $C_r(G\circ A)$ by $w_{\max}(1-T_r(G\circ A))$ proves the first inequality; bounding $C_r(G)$ below by $w_{\min}(1-T_r(G))$ proves the second. Separating the column term yields the refined bound using $w_2$, and the determinant bound $b'\le1/m!$ is Hadamard's inequality. For $r=m-1$, compare the shape $(m-1,1)$ against the column in the product to obtain the displayed ratio (also one when $m=2$). For $r=1$ only the column survives. No individual-sector monotonicity or general no-boost claim follows.
\end{proof}

\subsection{The local variational obstruction and infinite boost families}
The classical Bapat--Sunder eigenvalue test concerns
$F_{G,ij}=G_{ij}\operatorname{per}G(i,j)$, where $G(i,j)$ deletes row $i$ and column $j$. Laplace expansion gives row and column sums $\per G$, and $F_G$ is Hermitian. For normalized tags $t_i=(e_0+u z_i)/\sqrt{1+u^2\|z_i\|^2}$ with $z_i\perp e_0$, their Gram expands as
\[
 A_{ij}=1+u^2\big(\langle z_i,z_j\rangle-(\|z_i\|^2+\|z_j\|^2)/2\big)+O(u^4).
\]
The coefficient of $u^2$ in $\per(G\circ A)$ is
$\sum_{ij}F_{G,ij}\langle z_i,z_j\rangle-\per G\sum_i\|z_i\|^2$, by permanental differentiation. Taking all $z_i$ in one common direction realizes the Hermitian quadratic form of $F_G$ up to transpose convention. Thus $\lambda_{\max}(F_G)>\per G$ suffices for arbitrary small boosting tags; the reverse inequality is necessary for global no boost but is not claimed sufficient. The eigenvalue conjecture itself is false over the complex field \cite{druryeig}; the analogous real assertion was also disproved by Chalmers \cite{chalmers}. This is a derivative test distinct from the full regular Schur-power optimum.

From any strictly boosting correlation pair $(G_0,A_0)$ of size $b$, form $G=G_0\oplus J_{n-b}$ and $A=A_0\oplus J_{n-b}$, where $J_k$ is the all-ones correlation of size $k$. Permanents multiply on direct sums, so the same strict boost ratio is preserved and $D(G)=\per G_0\,(n-b)!/n!\sim\per G_0\,n^{-b}$. For example the size-seven complex counterexample of Drury \cite{drury} has $\per G_0=45$ and $\per(G_0\circ A_0)=6185/128>45$. Repeating the base pair in $k$ disjoint blocks raises its ratio to the $k$-th power. Positive-definite variants follow by continuity after replacing each correlation $C$ by $(1-t)C+tI$ for sufficiently small positive $t$ (depending on the chosen finite pair). These lower families do not settle the sharp worst-case no-boost threshold.

\section{Rank-copy separation and the star obstruction}\label{sec:rank}
Use the replicated determinant experiment of \eqref{eq:rep}; its variables are arbitrary complex matrices between copy spaces. Equality always means equality of the whole polynomial, not equality at a single scalar probe.

\begin{theorem}[Rank-Copy Separation]\label{thm:rankcopy}
For any ranks $r_i$, the profile $c_i=r_i$ separates every labeled common-unitary subspace orbit. A fixed finite profile also admits a uniform Hölder inverse modulus on its compact feasible set.
\end{theorem}
\begin{proof}
The proof below is a direct finite-level trace separation for the block pencils; compare the related free-locus theory of Klep--Vol\v{c}i\v{c} \cite{procesi}. Write $G_{ij}=U_i^*U_j$, $H_{ij}=V_i^*V_j$ in chosen orthonormal frames. With $Z=tI-M$, equality of amplified determinants implies equality of the power traces of the block matrices with entries $M_{ij}\otimes G_{ij}$ and $M_{ij}\otimes H_{ij}$ by Newton identities. For each length $l$ and closed block word $w$, let $d_w=\Tr G_w-\Tr H_w$. The trace difference is the polynomial $\sum_w\Tr M_w\,d_w$. Because $c_i=r_i$, both $M=\overline G$ and $M=\overline H$ are legal evaluations. Their difference gives $\sum_w|d_w|^2=0$. Thus every projection trace word agrees, including repeated labels. Lemma~\ref{lem:trace} gives unitary equivalence. If coefficient differences are $\delta$, boundedness of fixed-size Gram entries and Newton polynomials gives $\sum_w|d_w|^2=O_l(\delta)$, for every fixed length. Compactness gives a qualitative modulus; a quantitative Hölder modulus follows from the real polynomial separation map on pairs of Hermitian projector tuples: its zero set on the compact algebraic feasible space consists exactly of common-unitary pairs. Apply the semialgebraic Lojasiewicz inequality to distance to that set, using the defining projector and rank equations in addition to the determinant coefficient differences. On the feasible space distance to that zero set controls common-unitary orbit distance by the triangle inequality. The constants and exponent depend on the fixed dimensions and ranks; no efficient finite-shot algorithm is implied.
\end{proof}

When the overlap graph is a forest, every balanced contingency table supported on its edges is symmetric: remove a leaf, equate its incoming and outgoing counts, and iterate. In the unreplicated polynomial transposing $Z$ is therefore invisible. Since $D_{\bar G}(Z)=D_G(Z^T)$, complex conjugation is invisible. This obstruction may persist even when many scalar coefficients are known.

For a star write the center as $0$ of rank $r$ and the mutually orthogonal leaves as $i=1,\dots,q$ of ranks $n_i$. Set $A_i=U_0^*P_iU_0$. These obey $A_i\succeq0$, $\rank A_i\le n_i$, $\sum_i A_i\preceq I$, and $\rank(I-\sum_iA_i)\le d-\sum_i n_i$. Conversely realize any such tuple by stacking square-root factorizations of the $A_i$ into mutually orthogonal leaf spaces, and a residual factor into their orthogonal complement. The resulting stack is an isometry. Two stars are equivalent exactly when their $A_i$ are simultaneously unitarily conjugate: after aligning center frames, their cross Gram matrices differ only by a unitary on each orthogonal leaf, by polar decomposition. Block elimination of the leaf diagonal blocks gives the replicated formula
\[
 D_G^{\bf c}(Z)=\left(\prod_i \det(Z_{ii})^{n_i}\right)
 \det\left(Z_{00}\otimes I_r-\sum_i M_i\otimes A_i\right),
 \quad M_i=Z_{0i}Z_{ii}^{-1}Z_{i0}.
\]
It holds first for invertible diagonal leaf variables, then by polynomial continuation. The $M_i$ range over matrices of rank at most $c_i$. For one center copy this is only a scalar determinant pencil, and increasing leaf copies never improves it.

\begin{theorem}[Star classification and active-rank bound]\label{thm:star}
In ample ambient dimension, the unreplicated star experiment is injective for all stars of given center and leaf ranks exactly in the following cases: $r=1$ or $q=1$; or $q=2$ and either $r\le2$ or at least one leaf has rank one. For a general star put $a=\rank\sum_iA_i$. Center copies $c_0\ge a$ and leaf copies $c_i\ge\rank A_i$ suffice (using at least one copy each).
\end{theorem}
\begin{proof}
For rank one the center scalars are the overlaps. With one leaf the spectrum of its compression suffices. For two leaves, if one compression is rank one $xx^*$, the scalar determinant lemma recovers $x^*(tI-uA)^{-1}x$; its residues at distinct eigenvalues recover squared norms of components of $x$ in every eigenspace. These are precisely the joint orbit invariants. For rank two, write Hermitian matrices in the Pauli basis $A_i=\alpha_iI+v_i\cdot\sigma$. The scalar pencil gives the $\alpha_i$ and the real vector Gram of the $v_i$. Conjugation acts by $\mathrm{SO}(3)$; two vectors can always lift an orthogonal alignment to a proper one by reflection on their orthogonal complement. Three spanning vectors of opposite orientation give inequivalent compressions but identical pencils. Choose three small positive rank-one Pauli compressions, embed into any $r\ge2$ (zeros on the complement), and set further compressions zero. With sufficient ambient space the realization construction applies.

For two leaves and $r\ge3$, consider the three-dimensional pair, with $0<x<2$
\[
 A=\frac1{10}\diag(0,1,2),\qquad
 B_x=\frac1{10}\begin{pmatrix}2&\sqrt x&i\sqrt{4-2x}\\
 \sqrt x&2&\sqrt x\\ -i\sqrt{4-2x}&\sqrt x&2\end{pmatrix}.
\]
The three squared moduli sum to four and their complementary diagonal weighted sum is $2x+(4-2x)+0x=4$. The cyclic real triple product is zero. Consequently $\det(tI-uA-vB_x)$ is constant in $x$ by the explicit $3$-by-$3$ determinant expansion. The unscaled $B_x$ has eigenvalues $0,2,4$ (its zero-diagonal perturbation has eigenvalues $0,\pm2$), so $A,B_x$ are PSD rank two and sum strictly below identity. A unitary preserving $A$ must be diagonal on its distinct eigenspaces, and cannot change the off-diagonal magnitudes. Extend by zero to larger rank and use ample ambient dimension.

For the active-rank bound discard the common kernel of the $A_i$. Pad the active block into the center copy space and evaluate the determinant with $Z_{00}=tI$, $M_i=s_i\overline{A_i}$ or $s_i\overline{B_i}$ when comparing tuples on active spaces. The ranks are legal, and the Newton trace identity and difference-of-squares argument of Theorem~\ref{thm:rankcopy} separate the tuples. Equality also determines the active rank from the spectrum of $\sum_i A_i$ in the scalar pencil, so the two active spaces have the same dimension. The discarded zero corner contributes only a known power of $\det Z_{00}$. Trace-word separation of Hermitian tuples uses the same finite-dimensional $*$-algebra argument as Lemma~\ref{lem:trace}.
\end{proof}
We make no claim of the same negative classification for every small ambient dimension.

\begin{theorem}[Sharp rank-two and rank-one-leaf star recovery]\label{thm:doublestar}
For a rank-two center, two center copies and one copy of each rank-one leaf suffice. More generally the same profile suffices for arbitrary center rank when all leaf compressions have rank at most one.
\end{theorem}
\begin{proof}
Write $A_i=x_ix_i^*$. Put $M_i=t_i b_ib_i^*$ with $b_i\in\C^2$ and $Z_{00}=I$. Sylvester's determinant identity yields the generating polynomial of all principal minors of the Gram of $b_i\otimes x_i$. Diagonal and two-element minors recover norms and squared overlaps of the $x_i$. For a chordless cycle in their support graph, the cycle principal minor has only the identity, matching terms, and two full oriented cycle terms; the former are already known. Taking all $b_i=e_1$ recovers the real part of the unknown cycle product. Taking consecutive vectors on the cycle $e_1,e_1+e_2,e_1+i e_2,e_1,\dots$ gives a nonreal known cycle multiplier (the length-three case closes directly), hence recovers its imaginary part. Every cycle decomposes along chords into shorter cycles, dividing by the known positive squared chord overlap. A tree gauge then recovers the Gram up to vertex phases, equivalently the compression tuple up to common unitary. Zero compressions are omitted. For a rank-two center with arbitrary leaf ranks the same two-center profile also suffices if each leaf has at least two copies, by Theorem~\ref{thm:star}. For rank-two arbitrary compressions, one leaf copy still suffices: $M_1=aE_{11}, M_2=bE_{12}, M_3=cE_{21}$ extracts the coefficient $\Tr A_1\Tr(A_2A_3)-\Tr(A_1A_2A_3)$, exposing every oriented Pauli triple; the scalar experiment gives the real Gram, and these triples resolve the orientation. With at most two nonzero Pauli vectors the scalar orbit is already unique.
\end{proof}

\section{Particle--Hole Reduction and ambient thresholds}\label{sec:hole}
\begin{theorem}[Particle--Hole Reduction]\label{thm:hole}
Complementing any subspace preserves equality of replicated coherent determinant data at the same profile. The dimension of each common binary eigenspace of the labeled projections is determined already by unreplicated data. Removing their orthogonal direct sum gives an adaptive sufficient copy profile
\[
 c_i=\max(1,\min(r_i^\circ,d^\circ-r_i^\circ)),
\]
where the superscript denotes residual ranks and ambient dimension. In particular one copy per label suffices in ambient dimension at most three; two copies are sufficient and sometimes necessary in dimension four.
\end{theorem}
\begin{proof}
In an orthonormal exterior basis, Hodge antiunitarity $J_r=S_r\circ\text{conjugation}$ sends the decomposable wedge ray of a subspace to the wedge ray of its orthogonal complement. On density operators this gives the fixed invertible linear local map $X\mapsto S_r X^T S_r^*$, covariant for the unitary action (a determinant character cancels on density operators). Thus equality of common-frame twirls is invariant under any coordinatewise complement, with the same copy numbers. The determinant/twirl equivalence in Lemma~\ref{lem:equiv} transfers equality. This local transpose is not asserted to be a physical channel.

For a prescribed bit pattern $\sigma$, complement some labels to turn the desired common eigenspace into the portion of a selected center subspace orthogonal to every other label; if necessary choose the center to represent its complemented membership. Set inter-leaf variables to zero, reducing the determinant to the star scalar pencil irrespective of original leaf overlaps. The kernel multiplicity of $\sum_{j\ne0}U_0^*P_jU_0$ equals the intersection dimension sought. This also handles the all-zero pattern by complementing the selected center. Common eigenspaces are mutually orthogonal reducing summands. In adapted block frames each such space of dimension $b_\sigma$ contributes $\det(Z_{i,j:i,j\in S_\sigma})^{b_\sigma}$ in the scalar experiment, or the corresponding principal matrix of copy variables in the replicated experiment. Remove known factors by exact polynomial division; the remaining data are those of the residual tuple, for which complementing reduces ranks to $\min(r_i^\circ,d^\circ-r_i^\circ)$. Apply Theorem~\ref{thm:rankcopy} (if a rank is zero, ignore it). This proves the upper claims.

For sharpness in $d=4$ take a rank-two center and three orthogonal line leaves, with rank-one compressions $A_i=t(I+\sigma_i)$ for the three Pauli axes, $t=(3+\sqrt3)^{-1}$. Their sum has eigenvalues $1,(3-\sqrt3)/(3+\sqrt3)$, so the residual rank is one and the construction of the star fits into dimension four. Reflect one Pauli axis to change the orientation; all scalar pencils agree but the triples are not simultaneously unitarily equivalent. Extra common zero coordinates embed this example in any larger dimension, without restoring equivalence.
\end{proof}

\section{Clifford obstructions to small replication}\label{sec:clifford}
For $\ell\ge1$ put $g=2\ell+1$, $r=2^\ell$. Let $\Gamma_1,\dots,\Gamma_g$ be the standard Hermitian Pauli-string Clifford generators on $\C^r$, namely
\[
 \Gamma_{2j-1}=Z^{\otimes(j-1)}\otimes X\otimes I^{\otimes(\ell-j)},\quad
 \Gamma_{2j}=Z^{\otimes(j-1)}\otimes Y\otimes I^{\otimes(\ell-j)},\quad
 \Gamma_g=Z^{\otimes\ell}.
\]
They square to identity, anticommute, and their full ordered product is $i^\ell I$. Let $\Gamma'_i$ be the reflected tuple (negate the last generator). It is not jointly conjugate to the original, by the volume product. For small $\epsilon>0$ the two compression tuples $\epsilon(2I+\Gamma_i)$ and $\epsilon(2I+\Gamma'_i)$ fit into stars with rank-$r$ center and rank-$r$ leaves in sufficiently large ambient dimension.

\begin{theorem}[Clifford augmented-span blindness]\label{thm:clifford}
Suppose the complex $c$-square matrices $C,X_1,\dots,X_g$ span a complex subspace of dimension at most $g$. Then
\[
 \det(C\otimes I-\sum_iX_i\otimes\Gamma_i)
 =\det(C\otimes I-\sum_iX_i\otimes\Gamma'_i).
\]
Thus every center-copy profile $c^2\le2\ell+1$ is blind for the reflected pair irrespective of leaf replication. Conversely $\ell+1$ center copies and one per leaf distinguish this pair. In particular its minimum center-copy threshold lies between $\lfloor\sqrt{2\ell+1}\rfloor+1$ and $\ell+1$.
\end{theorem}
\begin{proof}
First suppose the coefficient matrices Hermitian. Every proper real orthogonal rotation of the generator span is implemented by conjugation: a plane rotation is implemented by the exponential of half its angle times the product of the two relevant Clifford generators; such rotations generate $\mathrm{SO}(g)$. If the $X_i$ are real-linearly dependent, reflect the index space across a nonzero real kernel vector. This leaves the pencil unchanged, and composing with the fixed reflection giving $\Gamma'$ yields a proper rotation. The determinants agree.

Otherwise $C=\sum_i a_iX_i$ with real $a_i$. For $\|a\|>1$ set $v=a/\|a\|$, $\lambda=1/\|a\|$. Rotate coordinates so their first axis is $v$. The pencil is $C\otimes(I-\lambda\Gamma(v))-\sum_{j=2}^gY_j\otimes\Gamma(v_j)$. Congruence by $I\otimes S$, $S=(I-\lambda\Gamma(v))^{-1/2}$, turns its first factor into $C\otimes I$. Anticommutation gives $S\Gamma(w)S=(1-\lambda^2)^{-1/2}\Gamma(w)$ for $w\perp v$ by the scalar functional calculus. The corresponding congruence for the reflected tuple has the same determinant factor, since $\Gamma(v)$ and $\Gamma'(v)$ have equal multiplicities of $\pm1$ (conjugate by any orthogonal Clifford generator). Reflection across $v$, composed with the fixed reflection, gives a proper rotation implementing the equivalence on the remaining perpendicular generators. The determinants therefore agree. For fixed independent Hermitian $X_i$ both determinants are polynomials in $a$; equality on the open set $\|a\|>1$ extends to all real $a$.

To extend to complex data, expand the augmented tuple in a fixed real Hermitian basis of the complex matrix space. Every real coefficient array of rank at most $g$ has a factorization $UV$ with real factors. The determinant difference after substituting $UV$ is a polynomial vanishing on all real factors; it vanishes on all complex factors too. This proves the claimed augmented-span result, including $c^2\le g$. The scalar $2I$ term of the compressions merely changes $C$ by a combination of the $X_i$.

For the converse let $c=\ell+1$ and choose $g$ rank-one matrix units consisting of $E_{11}$ and both directed units of each edge of the path $1-2-\cdots-c$. In the multilinear coefficient of the $g$-th power trace of $\sum_i z_i E_i\otimes\Gamma_i$, only cyclically ordered Euler tours of this directed path with the attached loop contribute. There is a unique tour up to cyclic rotation: every outward edge must be followed by the traversal of its entire remaining path before returning, and the loop specifies the start. All $g$ rotations have the same Clifford sign because $g$ is odd. The coefficient is therefore $\pm g r i^\ell$ for $\Gamma$, and its negative for $\Gamma'$. For the actual positive compressions $\epsilon(2I+\Gamma_i)$, expand the Clifford factor of that same multilinear coefficient. Every proper nonempty subset of distinct generators has trace zero: conjugating by a generator in the subset when its cardinality is even, or outside when it is odd, negates its product. The empty subset contributes the same $2^g r$ to each rotation. The coefficients for the two compression tuples are consequently $\epsilon^g g r(2^g\pm i^\ell)$, which differ by a nonzero complex number. Newton identities detect this difference in the determinant. All $E_i$ have rank one, so one copy of every leaf suffices. The path tour argument is the elementary graph mechanism behind familiar standard-polynomial constructions \cite{swan,amitsur}; no universal logarithmic separator for arbitrary stars follows from this family-specific result.
\end{proof}
The upper bound is logarithmic in center rank for these Clifford examples, and the bounds coincide for $\ell=1,2$. Conversely the lower bound shows no fixed universal copy count can separate arbitrary-rank stars.

\section{Rank-one edge overlaps and port-cycle separation}\label{sec:port}

Assume the overlap graph is simple and every nonzero cross Gram block $G_{ij}$ has rank one. Write it as $s_e u_pu_{\bar p}^*$, $s_e>0$, with a unit port vector $u_p$ in the endpoint center frame; phases along edges may be assigned to either side. Each vertex thus has a tuple of local port rays. The two-center star probes of Theorem~\ref{thm:doublestar}, obtained by setting unrelated cross variables to zero, recover all local ray tuples in their frames; their local Gram supports are known. Rank-one centers and degree at most two require only one local copy, since one or two rays are determined by norms and squared overlap.

After aligning all local ray tuples, choose phase representatives of the ports. An inequivalent second arrangement can then differ only by external edge gains $\eta_e\in U(1)$ relative to the first, with inverse gain on reversal. Define the port graph $\mathcal H$: its vertices are ports, internal edges join ports in the same original vertex whose inner product is nonzero, and external edges are the port matching $p-\bar p$ across the original overlap edges. Give internal edges gain one, and external oriented edges gain $\eta_e$.

\begin{lemma}[Gain criterion]\label{lem:gain}
The arrangements are equivalent if and only if every cycle of $\mathcal H$ has gain product one.
\end{lemma}
\begin{proof}
A unitary preserving all local rays must multiply their vectors by phases constant on every connected component of the local nonorthogonality graph. Conversely any such phases define a unitary on the orthogonal spans of these components, extended arbitrarily on their orthogonal complement. Thus the allowed phase gauges are precisely vertex phases constant on internal components. If all cycle gains are one, construct such a gauge by integrating gains along a spanning forest of $\mathcal H$; the internal edges have gain one, as required. The converse follows by telescoping.
\end{proof}

We give the coefficient mechanism and the integer cycle decomposition in detail. A selected arc set consists of distinct directed external arcs of the original overlap graph. Write $B_{pq}=\langle u_p,u_q\rangle$ for ports of the same original vertex, and zero otherwise. With scalar diagonal variables equal to one, rank-one determinant expansion yields for the squarefree arc monomial $Z_S$ the coefficient
\[
 [Z_S]D_G=\left(\prod_{\text{arcs }a\in S}s_a\right)
             \det B[R_S,C_S].
 \tag{*}\label{eq:arc}
\]
Here the ordering of source and target port lists is tied to the arc order (transposing both lists or using the opposite Gram convention has no effect on the argument). This follows by the matrix determinant lemma, writing the cross-block sum as $UV^*$ with one column for each directed arc and then taking the appropriate principal minor of $V^*U$. Under external gain changes the coefficient multiplies by the product of gains on the selected arcs. Diagonal port entries are one.

Call a simple cycle clean if it is chordless, and for every internal non-endpoint port of a maximal internal segment (a helper), its external partner lies outside the cycle, is orthogonal to all ports in the cycle, and is orthogonal to every other helper partner. Internal-only cycles are irrelevant to gains. Order simple cycles by the lexicographic pair (length, minus number of external edges).

\begin{lemma}[Clean cycle descent]\label{lem:clean}
Every simple cycle is an integral oriented sum of clean cycles and internal-only cycles, and the gain of each clean cycle is recovered from a nonzero coefficient \eqref{eq:arc}.
\end{lemma}
\begin{proof}
Chords split a cycle into two shorter cycles with opposite orientations on the inserted edge, so assume chordless. If a helper's partner lies in the cycle, the external matching edge is a chord; this is impossible. If a helper partner overlaps a cycle port $y$, insert the two-edge shortcut from helper $x$ through its partner to $y$. Both cycle arcs between $x,y$ have length at least three: a length-one arc would be a chord in the internal graph or would identify the unique external matching partner; a length-two arc would have to pass between the two distinct original vertices by another external edge, forcing the same original edge twice (simplicity), or use an impossible internal route. Thus both resulting cycles are shorter. If two helper partners overlap each other, insert the three-edge shortcut from one helper $x$ through its partner and the partner of the other to helper $y$. The two helpers lie at different original vertices because there is at most one original edge to a given neighboring vertex. The two original cycle arcs between them have length at least three; if one has length three, it uses at most one external edge, since helpers occur internally in their segments. Replacing that arc yields a cycle of equal length but more external edges; the other resulting cycle has length six and is shorter than the original. Indeed both arcs cannot have length three, as they would use two distinct external edges between the same two original vertices. In all cases the oriented cycles sum to the original, and are strictly lower in our order. Induction terminates with clean or internal-only cycles.

For a clean cycle select every external arc on it once in the cycle direction, and both directions of every helper's external matching edge. At an internal segment $p_0,\dots,p_L$, selected arcs give the row list $p_1,\dots,p_L$ and column list $p_0,\dots,p_{L-1}$, or vice versa depending on convention. The block of $B$ is triangular: entries beyond the first next-neighbor position vanish by chordlessness, and its consecutive neighbor inner products on the diagonal are nonzero. Distinct local segments have zero cross entries, also by chordlessness. Helper partners contribute a diagonal unit block, by cleanliness. Hence the determinant in \eqref{eq:arc} is nonzero. The backtracking helper gains cancel and the remaining oriented product is exactly the clean-cycle holonomy (or its conjugate under reversed convention). The coefficient ratio determines it.
\end{proof}

\begin{theorem}[Port-Cycle Separation]\label{thm:port}
For any simple overlap graph with rank-one nonzero cross blocks, a sufficient copy profile is two copies at vertices of rank at least two and degree at least three, and one elsewhere. Uniform two is sharp in this class. Polynomially many exact scalar formal coefficient readouts suffice for the phase step and local ray step.
\end{theorem}
\begin{proof}
The local ray step uses the projected star variables with the required center copies and one copy at each neighboring label; unused copies factor out. Theorem~\ref{thm:doublestar} applies because local compressions are rank one, and lower-degree cases were noted above. Given aligned local rays, the profile contains unreplicated data. Lemma~\ref{lem:clean} and the nonzero coefficient ratios show all cycle gains trivial for two arrangements with equal data. Lemma~\ref{lem:gain} completes separation. The rank-two three-leaf star from Theorem~\ref{thm:hole} proves sharpness.

For the polynomial certificate, let $N,M$ be the vertex and edge counts of $\mathcal H$ and give edges positive integral weight
\[
 w(e)=(N+1-\mathbf1_{e\ {\rm external}})2^{M+1}+2^{\operatorname{index}(e)},
 \quad 0\le\operatorname{index}(e)<M.
\]
For simple cycles this orders first by length, then by minus external count, then by a unique edge mask. All weights have polynomial bitlength. For every root take a shortest-path tree (within its component), and list all oriented fundamental cycles of this tree. There are at most $NM$ such candidates, the standard Horton construction \cite{horton}. Keep only clean cycles, ignoring internal-only ones. We claim they generate the full integral cycle group modulo internal cycles. Induct in increasing cycle weight. A nonclean cycle splits by Lemma~\ref{lem:clean} into lower-weight cycles. For a clean cycle root a shortest-path tree at one of its vertices. Its oriented fundamental cycles associated to the consecutive directed cycle edges sum to the original cycle as integral chains; the root paths telescope. Each candidate has weight at most that of the original: for endpoints of a cycle edge, use the two complementary directed root-to-endpoint arcs along the cycle as competing shortest routes. The two routes plus that edge have total length equal to the original cycle weight. Tree-path cancellation only reduces weight. Equality of weights forces equality of the edge mask, hence the same unoriented cycle, up to orientation. Thus either the clean cycle itself is among retained candidates or it is an integral sum of strictly lower-weight cycles. This proves the claim without relying on binary cycle-space generation.

The actual reconstruction can use arbitrary local reference rays with their known local Grams and positive external amplitudes. Reference blocks need not form a PSD full Gram before phase fitting, but their determinant coefficient formulas are algebraically known and clean coefficients nonzero. Ratios determine the unknown external gain products on the retained clean cycles. Solve the resulting integral character relations by a spanning-forest cycle basis and integer linear algebra. The remaining gauge is precisely the one in Lemma~\ref{lem:gain}; hence any consistent fitted phases give the genuine orbit. The local ray step admits the same Horton argument on each local support graph (using length alone before edge masks): a chordless cycle's two scalar principal-minor reads with the two tag choices in Theorem~\ref{thm:doublestar} give its complex holonomy, and these retained chordless cycles generate integrally. Pair magnitudes add only quadratically many observables. The count concerns exact formal coefficient readouts, not their finite-shot measurement accuracy, bit complexity of arbitrary real inputs, or experimental synthesis costs.
\end{proof}

For a forest one cannot in general omit a necessary two-copy center merely by replicating other vertices: take a vertex with at least three branches and rank at least two, make the incident compressions a small chiral Pauli triple, and choose mutually orthogonal branch supports (zero overlaps on unused allowed edges). Even after replicating each other vertex, eliminating its branch blocks gives only scalar coefficients multiplying the corresponding central rank-one compression if the center has one copy. Transposing the central compression tuple leaves that scalar determinant invariant. This proves the obstruction for this constructed family; it does not classify minimum copy profiles for arbitrary fixed tuples or prescribed small ambient dimensions.

\begin{theorem}[Coordinatewise necessity with rank-separated outside branches]\label{thm:outside}
Fix a simple overlap graph with ranks $n_i$, and an ambient dimension $d\ge\sum_i n_i$. At a vertex $v$ of rank at least two, partition the incidence ports of each other vertex $i$ into at most $n_i$ nonempty groups. Join outside groups using all original external edges not incident with $v$. If the outside endpoints of the edges incident with $v$ meet at least three distinct components of this group graph, then there are inequivalent tuples realizing \emph{all} prescribed nonzero edges with rank-one cross blocks which have identical full determinant/word data whenever $v$ has one copy, regardless of replica counts elsewhere.
\end{theorem}
\begin{proof}
At every outside vertex assign mutually orthogonal unit rays to the chosen groups, all ports in each group collinear. At $v$ choose a ray for each outside component meeting its neighbors, using a chiral Pauli triple across three selected components, assigning any one of these rays to additional components. Use all desired nonzero edges with sufficiently small positive rank-one scales and identity diagonal blocks. Both this frame Gram and its variant conjugating only the center rays are strictly positive definite by choosing the norm of the off-diagonal part below one, hence realizable by Gram factorization in the stated ample ambient. The triple trace of the three selected local center rank-one projection compressions is nonreal and changes by conjugation; thus no simultaneous ambient unitary identifies the tuples.

For any replica counts outside $v$, the outside pencil preserves the orthogonal group-line decomposition: every diagonal block $Z_{ii}\otimes I$ preserves each group and the unused orthogonal complement, and outside external blocks connect only their assigned rays. Consequently it splits by outside group-graph components and inactive complements. Their determinant factors agree between tuples and are nonzero formal polynomials, as evaluation at the scalar identity exhibits. With one center copy, couplings from the center to each component all factor through the one center ray chosen for that component. Formal Schur elimination therefore contributes a scalar rational function times its center rank-one projector, where the scalar depends on outside probes, scales and outside blocks only. Conjugating every central ray transposes the remaining center pencil without altering its determinant. Multiplication by the identical outside determinant factors proves polynomial equality on the formal invertible locus, and hence everywhere. This is equivalent to equality of the enlarged word data. In particular deleting $v$ in a forest leaves distinct branches, satisfying the condition whenever its degree is at least three. In a cyclic graph the condition is also automatic when every outside rank is at least its incidence degree (choose singleton groups). We do not claim necessity of the criterion itself or sharpness in smaller ambient.
\end{proof}

\input{advances}

\section{Scope, reproducibility, and outstanding questions}
The fixed-dimension precision claims use the complete coherent full-word or common-frame twirl and explicitly given preparation assumptions, not the restricted binary sign measurement. A replicated experiment prepares fresh systems in the repeated fiber wedge states; it never creates copies of an unknown existing state. An independently supplied complete enlarged state is the unit of copy complexity, and fixed replica counts are not taken to grow with requested error. The independent auxiliary optimization admits entangled labels but does not solve product-tag optimization. The subpolynomial replication transfer invokes the cited external ABP theorem; the logarithmic upper via the Bogdanov--Wee conjecture is conditional. The compact-slice exponent uses stated classical smooth invariant and trace generation theorems with their exact scope, not a practical decoder.

Open questions include exact general-rank replica thresholds, general optimal multi-fiber inverse and statistical exponents, the four-label mixed count of two lines and two planes in dimension three, and optimal product-tag no-boost criteria. The polynomial scalar-probe and port-cycle readout bounds count exact expectations, not efficient experimental synthesis, runtime or dimension-uniform shot complexity. The source and accompanying reproduction archive preserve the complete earlier companion proofs and exact control lineage; the finite controls test algebraic mechanisms, not substitute for proofs. Related determinant-pencil distinctions are discussed by Vinnikov \cite{vinnikov} and principal-minor phase recovery by Loewy \cite{loewy}; the classical invariant machinery is explicitly cited throughout.

\section*{Disclosure and version history}
This manuscript is AI-assisted research by Skander Jeddi, with substantial ChatGPT/Codex assistance in proof development and exact checks. The earlier companion V1 (Zenodo \cite{companionv1}, Hexagon 2701.00353v1) and the original Slater V2 \cite{v2} are frozen. Neither internal AI proof review nor exact computations nor compilation constitute human peer review or formal kernel verification. No novelty or priority claim is made. 
\appendix
\section{The three companion inputs}\label{app:inputs}
For independent verification, we give the required arguments of V2 \cite{v2} (Sections 7, 16.4 and 18.1) in the conventions of this supplement. They use standard Schur--Weyl duality and Young's rule; no restriction $d\ge s$ or purity restriction on the Dual Twirl input is needed.

\subsection{Dual Twirl: operator-level reversible channels}
Let $K=\prod_i S_{n_i}$, $v=s!/|K|$, and $W_-\subseteq(\C^d)^{\otimes s}$ be the subspace on which $K$ acts by its sign character. For the ordinary word module on $\Omega=S_s/K$, choose representatives $g_x$. The encoding
\[
 V\psi=v^{-1/2}\sum_{x\in\Omega}\sgn(g_x)T_{g_x}\psi\otimes\ket{x}
\]
is independent of representatives, is isometric, and transforms by the diagonal sign. Denote the word reduction of $VXV^*$ by $B(X)$ and the common-unitary average of $X$ by $A(X)$, for an arbitrary density $X$ supported on $W_-$.

Schur--Weyl duality gives ambient sectors $\mathsf Q_\mu\otimes S^\mu$ for $\ell(\mu)\le d$, and the ordinary word module has sectors $S^\lambda\otimes L_\lambda$ with $L_\lambda=(S^\lambda)^K$. Choose real orthonormal Specht models and a real orthogonal sign intertwiner $J_\lambda:S^\lambda\to S^{\lambda^\top}$; let $j_\lambda$ denote its restriction from $L_\lambda$ onto the $K$-sign subspace. By matrix-coefficient orthogonality the word isometry takes $e_i\otimes l_a$ to $x\mapsto\sqrt{f^\lambda/v}(T_\lambda(g_x)l_a)_i$. In these coordinates the canonical word is $\bigoplus_\lambda \sqrt{f^\lambda/v}\sum_a l_a\otimes l_a$, with the second factor interpreted in the multiplicity space.

Only conjugate sectors $\mu=\lambda^\top$ pair in a diagonal-sign vector; their normalized paired Specht tensor is $\xi_\lambda=(f^\lambda)^{-1/2}\sum_i J_\lambda e_i\otimes e_i$. Thus $V\psi$ decomposes as $\bigoplus_\lambda C_\lambda\otimes\xi_\lambda$, with $C_\lambda\in\mathsf Q_{\lambda^\top}\otimes L_\lambda$. Contracting with $\sqrt v\bra{x_0}$ gives $\psi=\bigoplus_\lambda (I\otimes j_\lambda)C_\lambda$; crucially this identification is complex-linear. Put $\sigma_\lambda=\Tr_{\mathsf Q_{\lambda^\top}}\ket{C_\lambda}\bra{C_\lambda}$ and $q_\mu=\dim\mathsf Q_\mu$. Partial trace and Schur's lemma give
\[
 B(X)=\bigoplus_\lambda \frac{I_{f^\lambda}}{f^\lambda}\otimes\sigma_\lambda,\qquad
 A(X)=\bigoplus_\lambda \frac{I_{q_{\lambda^\top}}}{q_{\lambda^\top}}\otimes
                  j_\lambda\sigma_\lambda j_\lambda^*.
\]
These formulas extend by linearity from pure to arbitrary mixed $X$ with the promised support. The sums use only occurring paired sectors, including when $d<s$. Sector measurement, discarding the known mixed factor, applying $j_\lambda$ or its inverse on the sign subspace, and adjoining the other mixed factor define the two reversing CPTP maps. On impossible sectors or complement branches send their trace weight to a fixed density, making each channel CPTP everywhere. Consequently the two experiments have identical decision risks for any number of copies. For the conjugate-linear-first Gram convention the physical word density is the \emph{transpose} of the Gram of the signed orbit vectors divided by $v$; no transposition channel is invoked. For singleton inputs $K$ is trivial, hence every mixed density is covered.

\subsection{Two-fiber Johnson operator}
For ranks $a\ge b$ let $A_t$ be the distance-$t$ adjacency matrix on the $b$-subsets of $[s]$, $s=a+b$. The signed orbit vectors of the normalized wedge product have Gram
\[
 G_w=\sum_{t=0}^b\frac{(-1)^t e_t(x)}{\binom at\binom bt}A_t .
\]
Indeed cosets at distance $t$ can be compared using $t$ disjoint swaps, whose expectation is the Hilbert--Schmidt pairing of the normalized $t$-slot wedge reductions. These are the projectors onto $\bigwedge^t E$ and $\bigwedge^t F$ divided by $\binom at$ and $\binom bt$; their unnormalized trace pairing is $e_t(x)$. The sign of the swaps gives the displayed factor. This is a real symmetric operator, so the physical word density is $G_w/v$ without a transpose distinction.

For a coordinate arrangement with $r$ common lines set $G_r=\sum_t(-1)^t\binom rt A_t/(\binom at\binom bt)$. These auxiliary arrangements may live in a larger ambient space, but their operators all act on the same word space. Young's rule gives the multiplicity-free word sectors $(s-j,j)$, of dimension $f_j$. The distance-one Laplacian $L=abI-A_1$ has eigenvalue $\ell_j=j(s-j+1)$. Distance adjacency multiplication is tridiagonal in the distance index by counting a single exchange, and the coefficient of $A_t$ in $A_1^t$ is $(t!)^2$ by counting shortest exchange paths. The $A_r$ term in $G_r$ contributes the sign $(-1)^r$, and the leading coefficient of $A_r$ in $L$ contributes a second $(-1)^r$ because $A_1=abI-L$. The signs cancel; thus $G_r$ is a polynomial in $L$ of degree $r$ with leading coefficient $1/((a)_r(b)_r)$. The coordinate ambient word multiplicities have shape $(2^r,1^{s-2r})$, so only dominating partitions can occur by Young's rule. The sign-twisted image of $(s-j,j)$ has shape $(2^j,1^{s-2j})$ and hence vanishes for $j<r$. Since the $\ell_j$ are distinct, this proves
\[
 G_r=\frac{\prod_{i=0}^{r-1}(L-\ell_i I)}{(a)_r(b)_r}.
\]
If $R$ is a sum of independent Bernoulli$(x_i)$ variables, $\mathbb E\binom Rt=e_t(x)$. Thus $G_w=\sum_r w_r G_r$, and taking the fixed Johnson projectors yields exactly \eqref{eq:johnson}, since $\ell_j-\ell_i=(j-i)(s-j+1-i)$. This establishes the operator formula in any feasible ambient dimension.

\subsection{Sector-character comparison under tags}
Extend the physical word density $B$ by zero from its fixed-content weight space to $(\C^m)^{\otimes s}$. The determinant of the block Gram $C_E(Z)=(Z_{ij}U_i^*U_j)_{ij}$ obeys
\[
 D_E(Z)=\Tr(B Z^{\otimes s}).
\]
To see this, expand the trace on the word basis; for the canonical row, a contingency matrix $M$ occurs $|K|/\prod_{ij}M_{ij}!$ times and the signed Gram entry is $\prod_{ij}M_{ij}!\,[Z^M]D_E(Z)/|K|$ by the double-coset computation in Lemma~\ref{lem:equiv}. Simultaneous permutations give identical row sums and the factor $1/v$ cancels their count. The transpose in $B$ gives the stated trace convention. Schur--Weyl on the color tensor space and averaging over color conjugations yield
\[
 \int_{U(m)}D_E(VZV^*)\,dV
   =\sum_\lambda p_{\lambda^\top}
             \frac{s_\lambda(Z)}{s_\lambda(1^m)}.
\]
Here $p_{\lambda^\top}$ is the probability of the conjugate physical ambient sector, equivalently the ordinary word sector $\lambda$; absent sectors have weight zero.

For $Z$ positive definite, $C_E(Z)$ is a positive definite compression of $Z\otimes I_d$. Unit-vector tags of correlation $A$ replace $C_E(Z)$ by its Schur product with the lifted correlation matrix repeating $A_{ij}$ across the fiber block. This unital trace-preserving positive map majorizes the output spectrum by the input spectrum; concavity of $\log$ therefore increases the determinant (positive definiteness is preserved). Orthogonal tags provide the maximal determinant $\prod_i Z_{ii}^{n_i}$. Integrating over the color conjugations proves the normalized Schur-character comparison for every positive eigenvalue vector $z$, with the inequality continuing to nonnegative $z$ by the polynomial identity. In the line specialization the ordinary internal immanant weights $p_\mu(G)$ are the ambient probabilities; the word labels are $\mu^\top$. Thus the weights used in Theorem~\ref{thm:tail} are $s_{\mu^\top}(1^r)/s_{\mu^\top}(1^m)$, including at the boundary $z=(1^r,0^{m-r})$. No individual sector monotonicity other than the stated character consequences is asserted.

\end{document}

%% file: advances.tex
\section{Constructive trace and algebra recovery}\label{sec:constructive}
The rank-copy proof can be made constructive without guessing the unknown frames. All scalar substitutions in this section are formal operations on the recovered polynomial.
\begin{theorem}[Ordered-trace extraction]\label{thm:readout}
In a profile $1\le c_i\le n_i$, every ordered projection trace is determined if each underreplicated label $i$ occurs at most $c_i$ times in that word. Fully replicated labels have no occurrence restriction. At the full rank-copy profile a fixed finite set of such traces is a uniformly Lipschitz function of the coefficient vector on its compact feasible image.
\end{theorem}
\begin{proof}
Substituting $Z_{ii}=tI-M_{ii}$ and $Z_{ij}=-M_{ij}$ for $i\ne j$ in \eqref{eq:rep}, and applying Newton identities, gives
\[
 F_l(M)=\Tr([M_{ij}\otimes G_{ij}]^l)
       =\sum_{|w|=l} f_w(M)t_w,\qquad
 f_w(M)=\Tr M_w,\quad t_w=\Tr P_w.
\]
These are ordered closed block paths (with literal cyclic multiplicities). Fix a visit multidegree $(k_i)$; select the row-block multihomogeneous slice of $F_l$ of that degree, containing precisely those words. Let $T$ be the integer coefficient matrix whose columns are the polynomials $f_w$ in this slice. Its observed coefficient vector is $b=Tt$. We show $t\in\operatorname{im} T^{\mathsf T}$.
For a fully replicated label use its complete frame index set. At an underreplicated label choose weights $a_0,\dots,a_{c_i}$ by descending substitution in
\[
 \sum_{j=s}^{c_i}a_j\binom{n_i-s}{j-s}=1
 \qquad(0\le s\le c_i).
\]
Replace the frame blocks by subframes indexed by subsets of cardinality $j\le c_i$ and zero-pad their row and column blocks to the probe sizes. Any term in the actual trace expansion uses $s\le k_i\le c_i$ distinct indices at this label. Its weighted inclusion count is one by the displayed identity. Weights multiply over labels, so the sum of these smaller-probe evaluation vectors equals the actual $t$ simultaneously for all selected words. Evaluation vectors lie in $\operatorname{im} T^{\mathsf T}$, proving the assertion. This argument uses no unknown subframes in the decoder. If $S$ comprises independent rows spanning $T$, the universal rational readout is
\[
 t=S^{\mathsf T}(SS^{\mathsf T})^{-1}b_S .
\]
At the rank-copy profile there are no underreplicated labels. Newton coefficients are polynomial functions of the observed coefficients, bounded on the fixed compact coefficient set. Their finite-dimensional polynomial evaluation followed by this fixed linear extractor is Lipschitz there. Complex coordinates may throughout be viewed as real pairs.
\end{proof}

For the unital matrix $*$-algebra $\mathcal A$ generated by the projections, choose independent words as a basis, beginning with $I$. Test left multiplication of each accepted word by every $P_i$ using its Hilbert--Schmidt Gram matrix. At most $d^2$ words are accepted; when the queue is exhausted the span is closed under left multiplication and contains $I$, hence contains the whole algebra. The tested word lengths are at most $d^2$; lengths at most $2d^2+1$ suffice for the Gram and multiplication matrices. Thus $O(md^4)$ requested ordered traces suffice \emph{after} the universal readout stage. Find the center by linear commutation equations and split its real Hermitian basis into joint eigenspaces. Each abstract central simple block has dimension $s_j^2$, and the physical representation has multiplicity $\Tr(e_j)/s_j$, where $e_j$ is its central identity. From the left-regular block extract one irreducible copy by iterating commuting Hermitian eigenspace reductions. Restore the physical multiplicities by direct sums. This recovers the actual common-unitary projection orbit, rather than confusing the multiplicity in a regular representation with the physical one. Preprocessing the universal coefficient matrix, exact real arithmetic and spectral operations need not be polynomial-time.

\begin{theorem}[Stable compression to scalar expectations]\label{thm:compress}
Let $\mathcal C$ be the actual determinant-coefficient image of a fixed profile, and $D=\dim_{\mathbb R}\mathcal C$. Generically $2D+1$ fixed positive definite correlation probes give a bi-Lipschitz map from $\mathcal C$ into their real scalar evaluations. Rational probes with a positive certified lower constant exist and are effectively searchable.
\end{theorem}
\begin{proof}
The coefficient image is compact semialgebraic, using Stiefel-frame variables and polynomial elimination. Its normalized secants and their limits form a compact semialgebraic unit set $\mathcal S$ of dimension at most $2D$. Every secant polynomial has the diagonal scaling rule $p(TZT)=(\prod_a T_{aa}^{2r_a})p(Z)$ for replica ranks $r_a$. If a nonzero such polynomial vanished on positive definite unit-diagonal Hermitian probes, scaling would make it vanish on every positive definite Hermitian matrix, and hence identically (the real Hermitian basis is also a complex matrix basis). Thus for each fixed secant, the zero set in the open correlation-probe space of dimension $h$ has dimension at most $h-1$. The incidence set of secants annihilated by $q$ probes has dimension at most $2D+q(h-1)<qh$ when $q>2D$. Its projection is relatively closed by compactness of $\mathcal S$ and has empty interior and measure zero. On the complement the minimum norm of the evaluation vector over $\mathcal S$ is positive, giving both Lipschitz inequalities. Enumeration of rational probes and quantifier elimination on the real algebraic secant description can certify a good tuple and rational positive lower constant. If $\mathcal C$ is a singleton no probe is needed.
\end{proof}
The elementary bound $D\le\sum_i2n_i(d-n_i)$ can be reduced by fixing one fiber by a common unitary. Conversely fewer than $D$ continuous real scalar coordinates cannot embed $\mathcal C$, by invariance of domain on a top-dimensional semialgebraic stratum. These are counts of exact scalar expectations, not efficient inversion or polynomial-in-dimension shot bounds.

\section{Fixed and adaptive replica budgets}\label{sec:budgets}
\subsection{Mixed pencils and anchor certificates}
For arbitrary auxiliary dimension $h$ and ranks $\rank X_i\le c_i$, factor $X_i=L_i R_i$ with inner size $c_i$. Substitute $Z_{ij}=\delta_{ij} I-R_iL_j$ in \eqref{eq:rep} and apply Sylvester's determinant identity. The resulting observation is
\begin{equation}\label{eq:mixedpencil}
 \det\left(I-\sum_i X_i\otimes P_i\right).
\end{equation}
The same identity determines $\det(C\otimes I+\sum_i X_i\otimes P_i)$ with arbitrary central $C$ by normalization when invertible and polynomial continuation otherwise. Empty blocks in the first term of the substitution are zero.

Fix anchor labels $A$ and write $\mathcal A$ for their generated unital $*$-algebra. Replicate anchors to their effective rank (independent Hodge complementation is permitted), and other labels once. Theorem~\ref{thm:readout} recovers every $\Tr(W^*P_i)$ for an anchor word $W$ and any one outsider $i$. Thus in an aligned anchor frame the trace-orthogonal projection $E_\mathcal A(P_i)$ is determined by the Gram linear system. The certificate
\[
 P_i\in\mathcal A \quad\Longleftrightarrow\quad
 \norm{E_\mathcal A(P_i)}_F^2=\Tr P_i
\]
is Pythagoras. With equality it certifies recovery against \emph{all} equal-profile competitors, since their anchor frame aligns, the same functional is recovered, and their rank gives the same squared norm.

For an abstract algebra $\mathcal B=\bigoplus_j M_{s_j}(\C)$ define $f(\mathcal B)=\sum_j(2s_j-1)$. In physical dimension $d$ it lies between $1$ and $2d-1$. If $\mathcal B\subsetneq\mathcal B'$ with blocks $t_k$, let $m_{jk}$ be the restriction multiplicities, $t_k=\sum_jm_{jk}s_j$ and $q_j=\sum_km_{jk}\ge1$. Then
\[
 f(\mathcal B')-f(\mathcal B)
 =\sum_j(q_j-1)(2s_j-1)+\sum_jq_j-\#\{k\}\ge0 .
\]
Equality requires $q_j=1$ and every column a single $1$, which by dimension forces equality of algebras. Add one outsider failing the certificate until none remains. There are at most $2d-2$ strict additions, hence a final separating profile has at most
\[
 m+(2d-2)\max(0,\lfloor d/2\rfloor-1)
\]
wedge factors. Its data alone separate the actual tuple; earlier profiles may select anchors but are not needed for uniqueness of the final one.

\subsection{A logarithmic fixed-profile lower bound}
Here we strengthen the Clifford bound of Theorem~\ref{thm:clifford}, even with only three distinct labels. Use its generators with $R=2^\ell$, $g=2\ell+1$. Put $B_j=I+\Gamma_j/2$, so $A_j=B_j^2=5I/4+\Gamma_j$. In dimension $N=(g+1)R$ take
\[
 D=\operatorname{diag}(0I,1I,\dots,gI),\qquad
 T_{0j}=T_{j0}=B_j,\quad T_{ij}=0\ \text{otherwise}.
\]
Let $T'$ flip only the last Clifford generator. A unitary preserving $D$ is block diagonal, and intertwining $T,T'$ would conjugate all $A_j$ by one center block, impossible by opposite Clifford volume traces.
For $c<g$ and arbitrary $c$-square matrices $C,X,Y$, eliminate the $g$ diagonal blocks of the pencil
\[
 C\otimes I_N-X\otimes D-Y\otimes T .
\]
Apart from their identical determinant product, the result is $C\otimes I_R-\sum_j M_j\otimes A_j$, $M_j=Y(C-jX)^{-1}Y$. The adjugate of $C-zX$ has degree at most $c-1$ in $z$, so all $M_j$ lie in a space of dimension at most $c$. The augmented Clifford coefficient span has dimension at most $c+1\le g$. Theorem~\ref{thm:clifford} therefore proves equal determinants for $T,T'$, first on the invertible open set and then everywhere.

The sharp center threshold of this constructed pair is $g$ when leaves may be sufficiently replicated. For $c=g$ take $C=I$, $X=\diag(x_j)$ with distinct small positive $x_j$ (e.g.\ $x_j=(g+j+1)^{-1}$). The coefficient matrix $S=((1-i x_j)^{-1})_{ij}$ is invertible Cauchy. Congruence by $Y^{-1}\otimes I$ reduces the center to $Z\otimes I_R-\diag(F_j)$, where $Z=Y^{-2}$ and $F_j=\sum_i S_{ij}A_i$. Take $Z=zI+tP$ with $P$ the directed cyclic shift, $z$ large and $t$ small, so an invertible complex $Y$ exists. Put $H_j=zI-F_j$. The first cycle term of degree $g$ in $t$ is a nonzero common determinant multiplier times $\Tr(H_1^{-1}\cdots H_g^{-1})$. Writing each inverse as a scalar plus a Clifford vector term, the trace difference between chiralities is exactly the full $g$-vector contribution: proper odd products vanish, and the full alternating trace is $R i^\ell\det S$ with opposite sign, divided by common nonzero scalar denominators. Thus the coefficient differs.

Shift and positively scale $D,T$ to two positive compressions $E,F$ with $E+F<I$. For example take $\epsilon=(10g+10)^{-1}$, $E=\epsilon(D+I)$, $F=\epsilon(T+(3g+1)I)$; $\norm{T}\le(3/2)\sqrt g$ suffices for positivity. Realize these as a rank-$N$ center and two orthogonal rank-$N$ leaves in dimension $3N$ by stacking square-root factors of $E,F,I-E-F$. The same transformation realizes $T'$ and preserves the pencil identity. One center with fewer than $g$ copies is blind regardless of leaf counts, while $g$ leaf copies make the separating scalar matrices unrestricted. This is a true fixed-profile obstruction, not a limit on a single diagnostic pencil.

For equal effective ranks $r$, pad this construction with a common rank-$(r-N)$ orthogonal corner and extra unused dimensions when $r\ge N$, $d\ge r+2N$. Equivalence must preserve the common leaf intersection and hence the unpadded arrangement. Additional labels can duplicate a leaf. Any designated label can be the center, so \emph{every} label in a universal rank-only fixed profile must have at least $g$ copies. In balanced $d=2r$, choosing $\ell=\lfloor\log_2 r-\log_2\log_2r-3\rfloor$ for sufficiently large $r$ yields a universal lower of $\Omega(m\log r)$ factors, already for $m\ge3$. The same hard pair at a deficient label defeats a list of profiles all deficient at that label. These are counts of independently supplied coherent factors, not of independent copies of one state.

\subsection{Small-rank exact fixed-profile thresholds}
For completeness, effective rank two on all labels with $m\ge4,d\ge4$ has optimal universal rank-only budget $2m$; for effective rank three, $m\ge4,d\ge7$, it is $3m$. Here the lower holds independently at every designated center. For rank two take the center frame with rows $(1,1),(1,i),(1,-1-i),(1,0)$ divided by two in $\C^4$. Its first three orthogonal coordinate leaf compressions have nonreal triple trace. Opposite conjugate centers are indistinguishable with one center copy by the transposed scalar pencil. Replace the first three leaves by their three pairwise coordinate unions of dimension two, padding unused ambient dimensions. Exterior multiplication on the original orthogonal leaf factors is equivariant, takes their wedge product to the normalized wedge of each union, and carries exact twirl equality to equality at arbitrary requested union counts. Pairwise intersections recover the original lines, so inequivalence persists.

For the rank-three lower in six local dimensions, take $D_0=\diag(1/2,2/3,1)$, $u=(1,2,2)/3$, $v_0=(2,1,-2)/3$, $w_0=(2,-2,1)/3$, and $v=(3v_0+4iw_0)/5$, $w=(4v_0-3iw_0)/5$. The orthonormal triple $u,v,w$ gives three rank-two positive matrices
\[
 A=I-D_0^2,\quad B=D_0(uu^*+vv^*/2)D_0,\quad
 R_0=D_0(vv^*/2+ww^*)D_0
\]
summing to $I$. The cyclic product $B_{12}B_{23}B_{31}=-8/16875+4i/2025$ is nonreal; $A$ has simple spectrum, so the pair is not equivalent to its transposes. Normalize a size-two Hermitian coefficient pencil $C\otimes I-X\otimes A-Y\otimes B$ by positive $C$; two Hermitian size-two coefficients can be made jointly real symmetric by diagonalizing one and fixing the offdiagonal phase of the other. Transposing the entire pencil then gives equal determinants for the opposite pair, extending to complex coefficients by polynomial identity. Realize the three compressions as mutually orthogonal leaves of rank two and center of rank three by stacking their rank-two factors. Replacing $R_0$ by $I-A-B$ in the star pencil proves exact blindness of every center count at most two regardless of other counts. Add a common orthogonal line to the three leaves (not the center), and unused dimensions if needed, giving rank-three labels in dimension at least seven. The common leaf intersection and center restriction recover the unpadded witness. Additional labels duplicate leaves; complement effective ranks if required. Arbitrary designation of the center forces the asserted per-label lower. Rank-copy gives the matching upper.

\subsection{A subpolynomial upper, with an explicit external dependency}
We record the following additional transfer using the ABP identity-detection theorem of Balasubramanian--Majumdar \cite{bm}, Theorem 20 and the weighted linear-representation consequence after Corollary 21. Their preprint proves a detecting matrix size $2^{O((1+\log\log W)^2)}$ for a nonzero recognizable series of representation dimension at most $W$ (apply the homogeneous statement to its first nonzero homogeneous component). The present proof uses that result, does not independently prove it, and does not assume the separate Bogdanov--Wee conjecture.

\begin{theorem}[Uniform and adaptive replica transfer]\label{thm:abp}
Using the cited ABP theorem, put $K(d)=2^{O((1+\log\log(d+2))^2)}$, rounded upward to an integer. A uniform profile of $K(d)$ copies per label separates all arrangements, as does the effective-rank uniform profile. An adaptive final profile with at most $m+(2d-2)(K(d)-1)$ factors suffices against every competitor of each actual arrangement.
\end{theorem}
\begin{proof}
With $c$ copies each, \eqref{eq:mixedpencil} permits arbitrary $c$-square $X_i$. Equal data imply equality of every trace power of $\sum_i X_i\otimes P_i$ and its competitor. Differentiate power $k+1$ in the $i$th coefficient and use the nondegenerate bilinear matrix trace pairing. The resulting identity is
\[
 \sum_{|v|=k}\bigl(\Tr(P_iP_v)-\Tr(Q_iQ_v)\bigr)X_v=0 .
\]
If the tuples are inequivalent, one such formal series is nonzero by trace separation. It has a recognizable representation on $M_d\oplus M_d$ via right multiplication by $(P_j,Q_j)$, initial $(P_i,Q_i)$ and trace difference output, of dimension at most $2d^2$. Its first nonzero homogeneous component has degree below that dimension (the successive reachable spans cannot plateau before it). The external theorem detects a nonzero component at order $\le K(d)$, contradiction. Zero padding transfers a nonzero evaluation to the chosen larger order.

For anchors use the same coefficient budget, and put one outsider coefficient equal to $tH$ with $\rank H=1$. The derivative of the power traces gives the matrix polynomial with coefficients $\Tr(P_iP_v)$ for anchor words $v$. Rank-one $H$ span all matrix directions. For any difference of candidate trace functionals $\Tr(Y P_v)$ the recognizable dimension is at most $d^2$, so the same external theorem makes the finite identity tests sufficient for equality on the entire anchor algebra. Thus conditional expectation and the preceding strict-chain certificate apply without upgrading outsiders. At most $2d-2$ additions of anchors are used.
\end{proof}
Optimize by using whichever of this bound and the effective-rank bound is smaller. Conditional on the independent exponential ABP identity-size conjecture, the transfer gives $K(d)=O(\log d)$, matching the balanced logarithmic fixed-profile lower order. This conditional improvement is not asserted unconditionally.

An adaptive final lower also holds for a single arrangement: put $q$ packed three-label witnesses in mutually orthogonal $3N$ blocks, give every label the same rank-$(r-N)$ common orthogonal corner, and duplicate leaves if needed. If $m\ge3q$ and $d\ge r-N+3qN$, flipping just one of the designated centers preserves the entire determinant whenever it has fewer than $g$ replicas: the determinant factors by those orthogonal summands, with the same common-corner factor. The opposite witness is inequivalent since the common leaf intersection identifies the padded corner. Thus all $q$ centers must simultaneously reach $g$, costing at least $m+q(g-1)$ factors even in a final profile selected adaptively. In $d=2r$ choose $q=\min(\lfloor m/3\rfloor,\lfloor r/24\rfloor)$, and maximal $\ell\ge1$ with $N=(2\ell+2)2^\ell\le r/(3q)$. For $r\ge24$ this gives extras $\Omega(m\log(1+d/m))$. In particular for polynomially many labels in $d$, the adaptive upper and lower match their polynomial order (the upper retains its external theorem dependency, not an optimal logarithmic conclusion).

\subsection{Constituent-sensitive recovery and commuting components}
Let an irreducible projection test $S_i$ of dimension $s$ be fixed. The positive pencil
\begin{equation}\label{eq:lap}
 L(S,P)=\sum_i(\bar S_i\otimes I-I\otimes P_i)^2
        =(\sum_i\bar S_i)\otimes I+\sum_i(I-2\bar S_i)\otimes P_i
\end{equation}
has kernel the space of intertwiners $X$ with $P_iX=XS_i$ (column vectorization). Its nullity equals the multiplicity of the test type, by Schur's lemma and complete reducibility. At copy count $c\ge s$, \eqref{eq:mixedpencil} reads $\det(tI+L)$, whose order of vanishing at zero recovers that multiplicity. Therefore the maximal actual irreducible dimension suffices as a uniform profile against ALL competitors, because the multiplicity-weighted actual dimensions exhaust $d$.

If the actual arrangement has a positively weighted tight relation $\sum_i w_iP_i=\lambda I$, the scalar pencil forces this relation on competitors. In the corresponding weighted Laplacian use the scalar relation to absorb the $I\otimes P_i$ terms, leaving coefficient ranks $\rank S_i$; thus the maximal actual constituent rank of each label suffices (at least one). Another heterogeneous certificate follows by imposing selected eigenvector constraints $P_iXv=\epsilon Xv$ of the tests, with $\epsilon\in\{0,1\}$. If these constraints already give the full intertwiner kernel, use $k_i+1$ replicas where $k_i$ vectors for label $i$ were selected. Adding one omitted eigenvector at a time leaves the actual nullity unchanged; for each competitor equality of the nested kernel dimensions forces equality of kernels and hence the omitted constraint as well. These are exact adaptive geometric certificates with no universal bound on the number of selected vectors.

If labels split into connected components of their noncommutation graph, their generated algebras commute across components. The graph itself is read by one-copy pair moments, since
\[
 \norm{[P_i,P_j]}_F^2=2(\Tr(P_iP_j)-\Tr(P_iP_jP_iP_j)).
\]
The two terms are recoverable from the scalar two-label pencil using Newton trace powers and idempotence. For component $\mathcal A_l=\oplus_a M_{s_{la}}(\C)$ put $b_l=\max_a s_{la}$ and $f_l=\sum_a(2s_{la}-1)$. Anchor selection within each component needs at most $f_l-1$ upgraded labels, each at most $b_l$ copies. To see the outsider functional without using the external theorem, let $K$ be the projection onto $\ker L(S,P_A)$ for an anchor test type. The rank-one outsider coefficient derivative
\[
 \lim_{t\downarrow0} t\,\Tr((tI+L)^{-1}(H\otimes P_i))
 =\Tr(K(H\otimes P_i))
\]
is a formal Laurent coefficient of the logarithmic determinant derivative. For isometric inclusions $V_j$ of the test type, $K=s^{-1}\sum_j\ket{V_j}\!\bra{V_j}$ by vectorization. Matrix units $H$ read the entries of $\sum_j V_j^*P_iV_j$, hence the conditional expectation. All intermediate subalgebra simple sizes are bounded by $b_l$ by restriction of final simple representations.

To glue components without extra copies, take a direct sum (not tensor product) of the auxiliary test spaces of selected component types. In the block-diagonal resolvent add scalar off-diagonal matrix-unit links along a directed cycle of these spaces. The coefficient of the product of all cycle-link variables in the logarithmic determinant is, up to sign, the trace of the product of the resolvents and links, by the cyclic power series; only the full circuit contributes. Multiplying by the appropriate power of $t$ and taking the kernel residue gives $\Tr(B_1\cdots B_q)$ with $s_l B_l$ a chosen rank-one matrix unit of that component type in its physical representation. Since the component algebras commute, $\prod_l s_l\Tr(B_1\cdots B_q)$ is exactly the joint tensor-product multiplicity of those types. Thus all joint multiplicities are identified, not merely their marginal profiles. The final separating count is at most $m+\sum_l(f_l-1)(b_l-1)$, with each component's cap independently charged. A single-component full matrix algebra still requires the general bounds above.
\section{Uniform inverse precision in arbitrary rank}\label{sec:stability}
Write $\delta$ for the maximum absolute difference of the full complex rank-copy determinant coefficients, and use the squared-sum projector loss
\[
 \Delta(P,Q)=\min_{U\in\U(d)}
        \left(\sum_i\norm{P_i-UQ_iU^*}_F^2\right)^{1/2}.
\]
All ranks are fixed and known. The estimates here concern that full rank-copy profile; a different exact separating profile need not have the same quantitative inverse.

\begin{theorem}[Intrinsic constituent bound]\label{thm:intrinsic}
If the maximal actual irreducible constituent dimension of $P$ is $b$, then $\Delta(P,Q)\le C\delta^{1/(2bd)}$ against every same-rank $Q$. No constituent restriction or spectral gap of the competitor is required.
\end{theorem}
\begin{proof}
For projection tests $S$ of size $s\le b$, the characteristic coefficients of \eqref{eq:lap} differ by $O(\delta)$ between $P,Q$, uniformly in those tests: expand the trace powers into trace words and apply Theorem~\ref{thm:readout} through length $sd$. Its eigenvalues lie in $[0,m]$. Monic degree-$n$ polynomials with bounded real roots and coefficient error $\gamma$ have sorted root error $O(\gamma^{1/n})$: take the union of disks of radius $C\gamma^{1/n}$ around the first roots, slightly enlarging to avoid tangencies. On each component boundary the monic product exceeds the polynomial difference. Rouch\'e matches the counts within components of diameter at most $2n$ times the radius, and sorted real matching is optimal. Square roots of nonnegative eigenvalues consequently give uniform sorted singular-value error $e=C\delta^{1/(2bd)}$ for the rectangular intertwiner map $\mathcal D(S,P):X\mapsto(P_iX-XS_i)_i$. Changing the target tuple changes these singular values by at most its combined Frobenius perturbation.

For a tuple $A$ of size $s\ge2$ let $g(A)$ be the minimum combined commutator norm over traceless unit-Frobenius matrices; set $g=+\infty$ at $s=1$. A minimizer can be taken Hermitian by splitting into Hermitian real and imaginary parts. Its ordered eigenvalues have range at least $1/\sqrt s$, so some adjacent gap is at least $1/((s-1)\sqrt s)$. The corresponding two spectral blocks discard from each $A_i$ off-diagonal entries bounded by the commutator norm divided by that gap. Round the two positive compressions spectrally at $1/2$: this is a nearest orthogonal projection (minimize the trace formula in its eigenbasis), so costs at most the initial discarding error once more. Thus a split at gap $g(A)$ changes the combined tuple by at most $2(d-1)\sqrt d\,g(A)$.

Start $P$ in its actual irreducible decomposition and $Q$ as one block. At successive thresholds $e,H e,\dots,H^{2d-1}e$ split all qualifying blocks repeatedly. There are at most $2d-2$ splits total, so one stage $j\ge1$ has no split. Put $a_0=H^{j-1}e$, $\gamma=Ha_0$, and $M=(2d-2)2(d-1)\sqrt d$. All remaining blocks have self gap $>\gamma$, their total perturbation from the originals is at most $Ma_0$, and every reference block remains of size $\le b$. Fix $H$ large depending only on $d$ as below.

For two such robust blocks $S,T$, a unit-Frobenius rectangular $X$ with defect norm $u\le \gamma/(8d)$ has $X^*X$ and $XX^*$ within $2u/\gamma$ of the corresponding normalized identities, by the commutator identities and self gaps. Both are positive definite, hence the block sizes coincide and $\sigma_{\min}(X)\ge(2d)^{-1/2}$. Its polar unitary has combined defect $\le4du$: for $X=UV$, use $[V^2,S_i]$, divide the Sylvester equation for $[V,S_i]$ by eigenvalue sums at least $2/\sqrt{2d}$, and then use $(T_iU-US_i)V=(T_iX-XS_i)+U[V,S_i]$. There is at most one singular value of $\mathcal D(S,T)$ below $\gamma/(8d)$. Otherwise orthogonal unit vectors $X,Y$ of that defect would give traceless $X^*Y$ of norm at least $1/\sqrt{2d}$ with commutator norm at most $2u$, contradicting the self gap.

Put $r=(2M+1)a_0$, so sorted singulars of $\mathcal D(S,P')$ and $\mathcal D(S,Q')$ for the rounded tuples differ by at most $r$. Choose $A>8d^2+5$. Among the $4d^2+1$ disjoint intervals $(A^j r,A^{j+1}r]$ one contains no minimum singular value of any ordered pair from the at most $2d$ blocks. Write it $(a,c]$ and choose $H>8d A^{4d^2+1}(2M+1)$ so $c<\gamma/(8d)$. Join blocks whose minimum singular value is $\le a$. Each join has equal sizes and a polar alignment with error at most $4da$. Along at most $2d-1$ joins the accumulated alignment is $<8d^2a<c$, so the endpoint minimum is also $\le a$ by the empty interval. The relation is therefore an equivalence relation. Each block in the class of $S$ contributes exactly one low singular value to $\mathcal D(S,P')$ or $\mathcal D(S,Q')$, and all others are $>c$. The midpoint of the empty interval is separated from either side by more than $r$; thus spectra matched to $r$ give identical class counts for every reference test. These classes already exhaust the $d$ reference dimensions, hence also the competitor dimensions. Pair the constituent blocks class by class and assemble the polar unitaries. The rounded distance is $O_d(a)$, and adding $Ma_0$ proves $O(e)$ since all thresholds are fixed multiples of $e$. The case $\delta=0$ follows from exact separation, and larger $\delta$ from compactness.
\end{proof}

A complementary bound uses the local geometry of the compact projection manifold, rather than actual self gaps. It depends on classical invariant theorems \cite{schwarz,raz,procesimatrix,lbp}, with their precise role made explicit below.
\begin{theorem}[Compact-slice degree modulus]\label{thm:slice}
Let $D(d)=2\lfloor d/2\rfloor^2+(d\bmod2)$. Uniformly for every pair of the fixed ranks,
\[
 \Delta(P,Q)\le C\delta^{1/D(d)} .
\]
In a sufficiently small saturated neighborhood of a fixed reference whose physical irreducible multiplicities are $m_i$, the exponent for any two tuples in that neighborhood improves to\[\frac{1}{\min(D(d),\sum_i m_i^2)}.\] In particular the inverse is locally Lipschitz at an irreducible reference. Constants of this local statement may depend on the neighborhood.
\end{theorem}
\begin{proof}
We detail the degree reduction. Quiver invariants are generated by traces of oriented cycles \cite{lbp}; matrix trace generators in size $n$ have degree at most $n^2$ by Razmyslov's degree bound \cite{raz,derksenmakam}. If a cycle visits a vertex of dimension $u$ more than $u^2$ times, cut it at those visits into nonempty endomorphism paths $B_j$ of that vertex. Apply the matrix trace generating identity in independent $B_j$, then extract the multihomogeneous degree one in every $B_j$. Every surviving product has each path used exactly once and each factor shorter than the original, since no factor uses more than $u^2$ paths. Substitution and induction reduce to cycles visiting each vertex at most its squared dimension. In particular the length is at most $\sum u_i^2$, and if vertex $i$ has no loops it is also at most $2\sum_{j\ne i}u_j^2$.

Let $\mathcal M$ be the product of fixed-rank Grassmannians, embedded as Hermitian projection tuples. Its tangent at $P_0$ consists of $P_{0i}X_i+X_iP_{0i}=X_i$. All stabilizers obtained by fixing successively additional tangent vectors are centralizers of enlarged Hermitian tuples. Their physical decompositions are
$\C^d=\bigoplus_l\C^{s_l}\otimes\C^{u_l}$, their groups $\prod_l\U(u_l)$, with $\sum s_lu_l=d$. In complexified tangent block $(l,k)$ the variable space is
\[
 \{A:S_{il}A+AS_{ik}=A\}\otimes
              \operatorname{Hom}(\C^{u_k},\C^{u_l}),
\]
where $S_{il}$ is the reference projection on the first factor. The coefficient space has trivial stabilizer action. Choosing its basis identifies the complex tangent with a quiver representation. If $s_l=1$, that type has no loops because $2S_{il}-1$ is a nonzero scalar for each label. The complex invariant generators restrict to real and imaginary parts generating the real invariant ring (complexify the product of unitary groups). Restrictions to invariant real subspaces generate too, by equivariant orthogonal projection.

Write $k=\lfloor d/2\rfloor$. If all $u_l\le k$, the integer sum of squares subject to $\sum u_l\le d$ is at most $2k^2+(d\bmod2)$ by concentration of parts. Otherwise the unique larger vertex has $s_l=1$ and no loops; the remaining total is at most $k$, so the no-loop bound is at most $2k^2$. Thus every successive stabilizer subrepresentation of this tangent has generating degree at most $D(d)$. If the original multiplicities are $m_i$ and a descendant has multiplicities $u_l$, restriction of the enlarged simple modules gives $m_i=\sum_l a_{il}u_l$, each column nonempty. Hence $\sum_i m_i^2\ge\sum_lu_l^2$ gives the refined degree bound $D_0=\min(D(d),\sum_i m_i^2)$ at every descendant.

We give the quantitative compact-slice step to specify why there is no product of exponents. For an orthogonal representation and all its successive stabilizer subrepresentations with homogeneous generator degrees at most a fixed $D_0$, the orbit distance on bounded sets is bounded by the generator discrepancy to the power $1/D_0$. Induct on stabilizer dimension (here connected unitary centralizers, so a proper stabilizer has smaller dimension). First consider the fixed-free space. At a unit vector $z$ use the compact-orbit tubular chart with normal fiber and stabilizer $H_z$. Any polynomial invariant $q$ of that normal fiber extends on a small saturated neighborhood as $q$ times a smooth invariant radial cutoff, and then by zero to a smooth invariant function of the whole representation. Schwarz's Theorem 1 \cite{schwarz} expresses that function as a smooth function of the global polynomial generating vector. Its discrepancy is therefore Lipschitz in the generating-vector discrepancy on bounded sets. Induction on the smaller stabilizer gives a local $1/D_0$ estimate in the normal slice, also an upper for the original orbit distance since the stabilizer fixes $z$. A finite saturated cover of the unit sphere makes the estimate uniform for pairs with maximum norm one: pairs sharing no cover member form a compact set of pairs with strictly positive minimum generator discrepancy (the generators separate orbits). For maximum norm $t\le1$, homogeneity of positive degrees at most $D_0$ gives discrepancy at scale one at most $t^{-D_0}$ times that at scale $t$; multiplying the orbit estimate by $t$ cancels this factor exactly. Fixed directions are separated off by orthogonal projection, and their coordinates are invariant polynomials; they are Lipschitz in generator discrepancy on compact sets. The same is true of generators restricted by that projection, so this reduction finishes the induction for arbitrary invariant subspaces.

Apply this to the normal tangent slice of the compact orbit in $\mathcal M$ at $P_0$. A smooth invariant cutoff extension from the normal exponential chart extends also to the ambient Hermitian representation using the equivariant tubular projection onto $\mathcal M$. Schwarz now makes those local slice generators smooth functions of the ambient trace generators. Their differences are Lipschitz in $\delta$ by Theorem~\ref{thm:readout}. The normal exponential map on a small fixed ball is Lipschitz and equivariant under the stabilizer, so the slice estimate transfers to the physical projection loss with exponent $1/D_0$. Finally a finite saturated cover of compact $\mathcal M$ yields the global weaker exponent: pairs sharing no cover neighborhood have positive minimum $\delta$ by compactness and exact separation. This gives a uniform constant, though not a computational estimate of its size.
\end{proof}

Together with fixed bounded permutation-observable estimates for the full coefficients, either exponent yields a finite-shot upper at fixed ranks: fit the measured coefficients to their compact feasible set and select any preimage. The error in fitted coefficients is at most twice measurement error. In particular the last theorem gives $O(\varepsilon^{-2D(d)}\log(1/\alpha))$ independent enlarged preparations for recovery error $\varepsilon$ with probability at least $1-\alpha$. Constants and postprocessing costs may be very large. The intrinsic bound of Theorem~\ref{thm:intrinsic} can be better on a reference class with small $b$.

For a commuting reference a sharper comparison against arbitrary competitors is $\Delta=O(\sqrt\delta)$. The commutator identity following \eqref{eq:lap} gives $\norm{[Q_i,Q_j]}_F=O(\sqrt\delta)$. Inductively pinch each subsequent projection against the joint blocks of already rounded commuting projections, then round spectrally at $1/2$. Pinchings are Hilbert--Schmidt contractions, commute with previous commuting projections, and $\norm{A-\mathcal E_R A}_F=\norm{[A,R]}_F$ for projection pinching. The accumulated perturbation at fixed $m$ is $O(\sqrt\delta)$. Joint binary multiplicities are integer traces of products of selected projections or complements. Each differs from that of the reference by $O(\sqrt\delta)$ by telescoping and trace readout, hence agrees exactly for small $\delta$. Joint eigenbases align the rounded tuple. This result uses a commuting reference itself, not just nearby reference types.

\section{Sharp two-fiber quantum recovery and winding lower bounds}\label{sec:sharpquantum}
We next turn fixed-profile coefficient estimates into precise ideal quantum rates. A common support observation avoids a spurious loss at endpoint spectra.

\begin{lemma}[Complex orbit support and testing]\label{lem:support}
Let $w_0$ be a tensor of the normalized labeled wedges, with any fixed positive coherent replica counts. The complex span of its common-unitary orbit equals the complex span of its $\mathrm{GL}_d(\C)$ orbit. The Haar twirl of $w_0$ is positive definite on that span. Any family of subspace configurations in the same complex orbit converging to the reference has a uniformly positive floor on that common support for all sufficiently close members.
\end{lemma}
\begin{proof}
The unitary orbit span is invariant under the derived representation of skew-Hermitian matrices. By complex linearity it is invariant also under Hermitian matrices and their exponentials, hence every complex invertible matrix by polar decomposition. On wedge factors a complex invertible map transports the normalized wedge to a nonzero scalar times the transported subspace's wedge. The kernel of the reference twirl is exactly the perpendicular of the unitary orbit span: the integral of each continuous nonnegative squared overlap vanishes precisely when it vanishes everywhere. Finite-dimensional positivity on its support and continuity in local orthonormal frames prove the floor assertion.
\end{proof}
The full coefficient vector and full twirl are linearly norm-equivalent on their difference space. Indeed the fixed double-coset factors in Lemma~\ref{lem:equiv} recover all permutation expectations. A commutant element pairing to zero with every permutation pairs to zero with its own adjoint, since they span the commutant. The inverse linear map on that finite-dimensional range is bounded, including when permutations are dependent. Thus coefficient error $\delta$ implies full density trace norm difference $O(\delta)$.

On common support with $\sigma\ge cI$, the quantum relative entropy satisfies
\[
 D(\rho\Vert\sigma)
 \le \log\Tr(\rho^2\sigma^{-1})
 \le \Tr((\rho-\sigma)^2\sigma^{-1})
 \le c^{-1}\norm{\rho-\sigma}_F^2 .
\]
The first inequality is Jensen in the two eigenbases with weights $p_i|\langle i,j\rangle|^2$; the second uses trace normalization and $\log(1+x)\le x$. For the logarithmic-confidence lower we can also use canonical purifications. If both states have floor $c$, the square-root Sylvester equation gives
$\norm{\sqrt\rho-\sqrt\sigma}_F\le\norm{\rho-\sigma}_F/(2\sqrt c)$. The purification overlap $s=\Tr(\sqrt\rho\sqrt\sigma)$ is at least $1-C\norm{\rho-\sigma}_F^2$. For $T$ independent copies the optimal equal-prior error is at least $s^{2T}/4$ (partial trace contraction and the pure-state trace distance). Thus when the density difference is $O(\beta)$, the copy lower is $\Omega(\beta^{-2}\log(1/\alpha))$ for $\alpha\le1/8$; for $1/8\le\alpha\le1/3$ the constant-confidence relative entropy and quantum Pinsker bound gives the same order. Arbitrary collective measurements are included.

\begin{theorem}[Sharp Frobenius precision for two fibers]\label{thm:twoend}
For ranks $a\ge b$ put $h=\max(0,a+b-d)$ and $k=b-h$. For any fixed positive coherent replica counts the sharp minimax ideal copy count for Frobenius orbit error $\varepsilon$ is
\[
 \Theta\bigl(\varepsilon^{-4k}\log(1/\alpha)\bigr),
 \qquad 0<\alpha\le1/3,\quad k>0,
\]
with constants depending on the fixed profile. The inverse coefficient exponent is sharply $1/(2k)$. If $k=0$ the orbit is unique. This is different from the squared-cosine loss of Theorem~\ref{thm:johnson}.
\end{theorem}
\begin{proof}
Discard all but one wedge of each label; the marginal twirl is the one-wedge-per-fiber experiment. Its determinant in principal coordinates is $z_{11}^{a-b}\prod_j(z_{11}z_{22}-x_j z_{12}z_{21})$. Remove the $h$ forced ones by polynomial division from the monic root polynomial. Coefficient error $\delta$ gives matched free squared-cosine error $O(\delta^{1/k})$ by root matching. Realize each pair with the same first subspace and second frame consisting of $h$ shared directions and free two-plane vectors $\sqrt{x_j}e_j+\sqrt{1-x_j}f_j$. The inequalities for square roots give frame and orbit error $O(\delta^{1/(2k)})$. Bounded coefficient estimation gives the upper count.

For the lower take the positive roots $u_i=i$ of a degree-$k$ monic polynomial and the distinct positive roots $v_i$ of a sufficiently small nonzero constant perturbation. Their elementary vectors differ only in degree $k$. Use free values $x_i=t u_i,y_i=t v_i$, $t>0$ small. The entire amplified determinant with arbitrary fixed counts $c_1,c_2$ factors, by simultaneous principal-direction row/column shuffling, as
\[
 \det(Z_{11})^{a-b}
 \prod_{j=1}^b
  \det\begin{pmatrix}Z_{11}&\sqrt{x_j}Z_{12}\\
              \sqrt{x_j}Z_{21}&Z_{22}\end{pmatrix}.
\]
Row/column balance makes each local polynomial even in $\sqrt{x_j}$. Removing the common forced-one factors, every coefficient is symmetric polynomial in the free roots, thus polynomial in their elementary vector. All amplified coefficient differences are $O(t^k)$, with the reverse order witness by the smaller marginal. Products of projections have singular values $\sqrt{x_j}$ including forced ones and zeros. Their difference is $\Theta(\sqrt t)$, and singular-value Lipschitz continuity under operator-norm perturbation of the product bounds orbit loss below by a fixed multiple of this quantity. Both canonical configurations converge to the same minimal-intersection reference ($h$ shared directions, otherwise orthogonal). Minimal-intersection pairs are a single complex $\mathrm{GL}_d$ orbit by choosing a common basis of their intersection and extending the separate bases. Lemma~\ref{lem:support} gives the common floor, so the previous full-state and testing bounds with $\beta=t^k$ apply. Choose $t$ a fixed large multiple of $\varepsilon^2$ to separate the two recovery balls.
\end{proof}

For multiple labels there is a higher-rank obstruction which complements the arbitrary-dimension upper.
\begin{theorem}[Block winding lower]\label{thm:winding}
For $m\ge3$ equal ranks $r$ and $d\ge mr$, any fixed positive coherent replica counts admit actual pairs with coefficient discrepancy $\Theta(t^{mr})$, orbit loss $\Theta(t)$ and ideal minimax lower $\Omega(\varepsilon^{-2mr}\log(1/\alpha))$. At $d=mr$ the constructed reference maximal irreducible block dimension is $m$.
\end{theorem}
\begin{proof}
Use a cycle of block correlations with diagonal $I_r$, each forward edge $t I_r$ except closing edge $tU$, reverse edges adjoints, and all nonedges zero. Take $U$ diagonal with the $r$-th roots of unity and $U'=\exp(\pi i/r)U$. Their Grams are positive definite for $t<1/2$ by block row-sum norm bound and converge to the orthogonal direct-sum configuration. Diagonal channels split the amplified determinant into $r$ scalar-channel determinants with the same formal scalar probes. Each term in a channel has $t$-degree $L$ and winding power $\lambda^q$ in its closing-edge eigenvalue: balance at each label makes the net forward count on all edges $q$, so $L\ge m|q|$. The full coefficient of $t^L$ is a symmetric Laurent polynomial of the eigenvalues, and each homogeneous total winding $q$ satisfies $L\ge m|q|$. Evaluation on the $r$-th roots is unchanged under a primitive $r$-th-root rotation, so it vanishes unless $r\mid q$. For $L<mr$ only the invariant $q=0$ contributes. This proves cancellation for the entire coefficient vector, at arbitrary fixed counts. For a witness take identity diagonal probes and one directed scalar replica-entry per cycle edge, all other entries zero. The channel determinant is $1+(-1)^{m-1}t^m\lambda$, so the full product's degree-$mr$ term changes sign. Hence the coefficient order is exactly $t^{mr}$.

A gauge loop product differs from any unitary conjugate of its competitor by Frobenius norm at least $2/\sqrt r$, since their $r$-th powers are $I,-I$ and telescoping powers gives that lower bound. Telescoping the normalized edge matrices gives summed cross-Gram errors at least $2t/\sqrt r$. After aligning actual projections by a common unitary, Procrustes aligns their frame gauges with frame errors at most their projector Frobenius errors (use $1-s\le1-s^2$ for the singular cosines $s$). Each cross-Gram error is bounded by the sum of endpoint frame errors. Thus orbit loss is $\Omega(t)$; the positive full Gram floor gives the upper $O(t)$ by square-root alignment. Each diagonal channel consists of $m$ spanning lines with connected cycle overlaps, hence irreducible: a reducing orthogonal decomposition must place each rank-one line wholly in one summand, and connectivity forces the same summand. The extra ambient complement is scalar.

The mutually orthogonal endpoint belongs to the complex orbit of all configurations with independently summing subspaces (map their concatenated independent bases), including the two families. Lemma~\ref{lem:support} therefore gives positive common support near it. Complete density differences are $O(t^{mr})$ and the testing bound gives the stated copy lower.
\end{proof}
The upper and lower intrinsic exponents at $d=mr$ for this reference class have the same order in $d$ for fixed $m$, with gap factor $2m$; no sharp multi-fiber exponent is asserted generally.
\section{Sharp small-ambient and mixed-profile statistical laws}\label{sec:small}
In dimensions two and three, Theorem~\ref{thm:slice} gives exponents $1/2,1/3$. In dimension two, with two or more nontrivial labels, duplicate the two rank-one types of the orthogonal-reference two-fiber example. This forces coefficient error $t^2$ with orbit loss $\Theta(t)$ and the sharp quantum count $\Theta(\varepsilon^{-4}\log(1/\alpha))$. In dimension three with at least three nontrivial line labels, duplicate the three active types in Theorem~\ref{thm:winding} at $m=3,r=1$; it works at arbitrary fixed counts, and the same type assignments have the sharp statistical count $\Theta(\varepsilon^{-6}\log(1/\alpha))$. Trivial zero or full ranks are fixed wedge-density factors, and duplicated types merely regroup the known factor ordering, so these lower bounds apply to the entire prescribed profile, with all collective tests.

For planes in dimension three use the linear Hodge identification $J:\wedge^{d-1}\C^d\to\C^d$, with $J(\wedge^{d-1}U)J^{-1}=\det(U)\bar U$. It sends the wedge density of a hyperplane $u^\perp$ to the transpose of the line density of $u$. After the fixed Hodge identifications, a mixed line/hyperplane twirl equals the all-line twirl partially transposed on the chosen plane factors. This is a bounded linear identity on the actual inputs, not a physical channel. Complementing projections preserves the intrinsic metric. Hence the same deterministic coefficient-order lower for three active underlying lines and their duplicates applies to every mixed rank pattern in $d=3$ with at least three nontrivial labels. For all-plane profiles the transpose is global, so transposing an entire collective POVM gives identical probabilities and the quantum lower also transfers. With at most one nontrivial label the orbit is unique; with exactly two, Theorem~\ref{thm:twoend} gives $k=1$.

The mixed quantum problem has a further distinction that cannot be read from its unweighted coefficient exponent.
\begin{theorem}[Sharp mixed triple precision]\label{thm:mixedtriple}
For three nontrivial labels, mixing lines and hyperplanes, in $d\ge3$, any fixed positive coherent replica counts give ideal Frobenius minimax copy complexity
\[
 \Theta\bigl(\varepsilon^{-4}\log(1/\alpha)\bigr),
 \qquad 0<\alpha\le1/3 .
\]
In particular the sharper statistical rate in dimension three need not equal the squared inverse coefficient exponent.
\end{theorem}
\begin{proof}
After Hodge identification and discarding extra factors take two primal lines and one conjugate line, with underlying Gram magnitudes $c=|g_{12}|$, $a=|g_{13}|$, $b=|g_{23}|$ and $z=g_{12}g_{23}g_{31}$. The dual ordering is their conjugate. Contract slot $i$ and the conjugate slot $3$ against the invariant normalized vector $d^{-1/2}\sum_j e_j\otimes\bar e_j$. Denote the two coisometries leaving the other primal slot by $C_{13},C_{23}$. On the pure product $w$ their outputs are $g_{31}u_2/\sqrt d$, $g_{32}u_1/\sqrt d$. The effects $K_{13},K_{23}$ given by their respective squared maps have probabilities $a^2/d,b^2/d$. Moreover $A=C_{13}^*C_{23}$ has expectation $\bar z/d$, with $A^*A=K_{23}$ and $AA^*=K_{13}$. These operators are invariant under the common action, so expectations and second moments hold in the twirl. The Hermitian parts of $A$ have squares bounded by $(K_{13}+K_{23})/2$, producing a variance bound proportional to $a^2+b^2$.

Let $\nu$ be a fixed multiple of $\sqrt{\log(1/\alpha)/T}$ for $T$ preparations. The two contraction probabilities give amplitude precisions $O(\nu)$ by Bernstein and square-rooting (when $p\le\nu^2$ both square roots are $O(\nu)$). Pair squares have precision $O(\nu)$, using also the same-type swap. Bernstein for both Hermitian parts of $A$ gives complex $z$ precision $O(\nu(a+b+\nu))$. Fit a feasible Gram to these intervals, allowing the last interval's radius from its own amplitudes. True data fit simultaneously by a union bound. Between the true and fitted Grams we then have pair-square errors $O(\nu)$, opposite-magnitude errors $O(\nu)$, and triangle error $O(\nu(a+b+a'+b'+\nu))$.

We prove the needed orbit bound $O(\sqrt\nu)$ at all ranks. Choose a fixed small constant $c_0=1/10$. In a tree phase gauge, a triangle compares its chord after division by the product $R$ of two tree magnitudes; the error is bounded by the triangle error divided by $R$, plus the comparison chord magnitude times the relative error of that product. For an opposite edge the magnitude error is $O(\nu)$; for a same-type nonzero edge of magnitude $r$ it is $O(\nu/r)$, always at most $O(\sqrt\nu)$.

If all three magnitudes are below $c_0$, the Grams are uniformly positive definite. Retain edges above $M\sqrt\nu$ and use a maximum-weight spanning forest, so every retained chord is no larger than either path edge. Omitted entries are $O(\sqrt\nu)$. A same-type chord has two opposite path edges; its phase-error quotient is $O(\nu(a+b+\nu)/(ab))=O(\sqrt\nu)$. An opposite chord no larger than the other opposite path edge $b$ gives $O(\nu/c)=O(\sqrt\nu)$. The relative magnitude factors cost at most $O(\sqrt\nu)$ because the chord is no larger than either tree edge. Thus full Gram error is $O(\sqrt\nu)$, which yields the same frame error by the positive spectral floor.

If $c\ge c_0$, gauge it and the larger opposite edge (say $a$) positive. If both opposite edges are $O(\nu)$ ignore their phases. Otherwise divide the triangle discrepancy by $ca$; it is $O(\nu)$ since $b\le a$. Relative magnitude errors multiplied by the chord likewise cost $O(\nu)$. If both opposite edges are $\ge c_0$, gauge those and divide by their product, obtaining full Gram error $O(\nu)$. In both cases the arbitrary-PSD square-root inequality gives frame error $O(\sqrt\nu)$.

In the last case one opposite edge $a\ge c_0$ is large and $b,c<c_0$. Gauge $a$ and $q=\max(b,c)$ positive, with effective size $q_*=\max(q,\sqrt\nu)$. If $q\ge M\sqrt\nu$, division by $a q$ and the magnitude bounds show that the remaining complex chord $w$ differs by $O(\nu/q_*)$; if $q<M\sqrt\nu$ both chords are already $O(\sqrt\nu)$. In either case
\[
 |q-q'|+|w-w'|=O(\nu/q_*),\qquad
 |q|+|q'|+|w|+|w'|=O(q_*).
\]
Choose the common vertex as $e_1$, its $q$-neighbor as
$q e_1+\sqrt{1-q^2}e_2$, and the third vector as $a e_1+x e_2+y e_3$ with
\[
 x=\frac{w-aq}{\sqrt{1-q^2}},\qquad
 y=\sqrt{1-a^2-|x|^2}\ge0 ,
\]
using the consistent Gram orientation. The denominator is bounded below. Thus $|x|+|x'|=O(q_*)$ and $|x-x'|=O(\nu/q_*)$, so the squared residual moduli differ by $O(\nu)$. Hence $|y-y'|=O(\sqrt\nu)$, including at a rank-degenerate Gram with $y=0$. All frame differences in this direct common alignment are $O(\sqrt\nu)$. This completes the weighted inverse and the copy upper by taking $\nu$ of order $\varepsilon^2$.

For a matching lower choose two independent lines in the SAME hyperplane, initially orthogonal, then with overlap $t$. Hold the plane fixed. Its underlying normal is orthogonal to both lines. All underlying-line overlap moments, even with arbitrary fixed replicas of each label, differ from the orthogonal reference by $O(t^2)$: every nonzero permutation path has balanced traversals of the sole pair edge. The full underlying-line state difference is of this order by the permutation linear inverse, and so is the mixed state difference by the fixed partial-transpose identity (not a channel). The actual mixed family is in one complex orbit: any two independent lines contained in a hyperplane are transported by extending their bases through that hyperplane and then the ambient space. Lemma~\ref{lem:support} applies to this \emph{restricted} orbit, proving a positive common-support floor near the chosen reference. The orbit distance is $\Theta(t)$ from the two-line product norm lower and obvious in-plane alignment. The testing bound gives $\Omega(\varepsilon^{-4}\log(1/\alpha))$. Global complementation interchanges the two mixed rank types and globally transposes the Hodge-identified state, preserving decision risks by transposing each collective POVM.
\end{proof}

\begin{theorem}[Mixed profiles containing a same-type triple in dimension three]\label{thm:mixedrich}
In $d=3$ with at least three nontrivial labels of one rank type (lines or planes), the ideal full rank-copy Frobenius minimax law is $\Theta(\varepsilon^{-6}\log(1/\alpha))$; its lower holds for any fixed positive replica counts.
\end{theorem}
\begin{proof}
It remains to show the lower for a mixed profile; the homogeneous case follows from Theorem~\ref{thm:winding}. Suppose there are three actual lines $i,j,k$, using the active triangle correlations of magnitude $t$ with holonomy sign $\pm$. For every opposite-type label take the actual plane $H=\Span(j,k)$; assign further same-type labels duplicates. Its normal $h$ has zero overlap with $j,k$ and can be phased to have nonnegative overlap with $i$. The squared overlap is
\[
 |\langle h,i\rangle|^2
    =1-\frac{2t^2\mp2t^3}{1-t^2}
\]
by the two-column Gram inverse. The two normal amplitudes differ $O(t^3)$ since both are near one. In the underlying-line Gram the added normal is a leaf attached only to $i$. Every nonzero permutation overlap product involving a changed triangle sign has an odd net winding on the active triangle after leaf traversal cancellation, and hence at least three active cross factors $t$. The sign-insensitive products change only by $O(t^3)$ from the leaf amplitude. This holds for every fixed repeated profile. Thus all full underlying-line moments and, by finite linear inversion and Hodge partial transpose, the actual mixed twirl differ by $O(t^3)$.

The actual orbit distance is $\Theta(t)$ already on the triangle (the plane spanned by $j,k$ changes by $O(t)$ since their Gram is uniformly positive). Moreover the actual configurations, including the $t=0$ reference, lie in a single restricted complex orbit: $i,j,k$ are independent lines and $H$ is their specified partial span. Transporting their bases transports $H$ and all duplicates. Lemma~\ref{lem:support} again supplies the common support floor on this family. The testing argument with $\beta=t^3$ proves the lower. If the active triple are planes, complement the entire construction; the opposite line is their specified pair intersection, and global transpose gives equivalent collective testing. Theorem~\ref{thm:slice} supplies the matching upper.
\end{proof}
For exactly two nontrivial labels Theorem~\ref{thm:twoend} gives order $\varepsilon^{-4}$ in $d=3$. The sole unresolved mixed nontrivial count in dimension three is two lines and two planes: a duplicate of the restricted-incidence lower in Theorem~\ref{thm:mixedtriple} gives $\Omega(\varepsilon^{-4}\log(1/\alpha))$, while Theorem~\ref{thm:slice} yields $O(\varepsilon^{-6}\log(1/\alpha))$. We do not extrapolate the three-label estimator to this four-label case.